\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{Random permutation graphs and the Lengauer–Tarjan pebbling conjecture}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{1 January 2027}

\usepackage{amsmath}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}
\newcommand{\prooflink}[2]{%
  \par\nobreak\vspace{4bp}
  \noindent{\fontsize{12bp}{16bp}\selectfont\sffamily
    \hyperlink{proof:#1}{#2 on
  page~\pageref*{proof:#1}}}%
}
\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage[labelfont=bf]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\newcommand{\prooflink}[2]{\par\hyperlink{proof-#1}{#2}\par}
\newenvironment{namedproof}[3]{%
  \begin{proof}[\hypertarget{proof-#2}{\mbox{}}#3 of #1~\ref{thm:#2}]%
  }{
\end{proof}}
\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  We resolve the Lengauer–Tarjan conjecture (1982) on sequential
black-white pebbling. Join two directed paths of $n$ vertices
each by a uniform random permutation matching. Even a player
who knows the matching and can guess values for later
verification needs cumulative space $\Omega(n^2)$ with
probability $1-\exp(-\Omega(n))$ over the matching.
Cumulative space sums occupancies after moves. The optimal
time with at most $S$ pebbles is $\Theta(n^2/S)$
simultaneously for $3\le S\le n$.

We encode a matching from a cheap play by cutting time into
nested intervals. A value carried across a cut pays for
describing where work can resume. Counting these descriptions
also handles a player who chooses which $k$ requests to keep.
With high probability, simultaneously for $1\le k\le n$,
the minimum cumulative space is
$\Theta(n+k^2)$ on the original paths and $\Theta(k+k^3/n)$
after compressing both paths to the retained endpoints.
These orders hold even if the player first inspects a random
$n$-cycle and chooses any nonidentity power as the matching.

A deterministic algorithm writes one matching for every stack
of $d\ge2$ paths in optimal output time, $\Theta(n\log n)$
steps on sequential tapes or $\Theta(n)$ word operations.
Minimum cumulative space is $\Theta(dn^2)$ even after deleting
or redirecting a small constant fraction of requests at each
interface. On two paths, retaining any fraction $\delta$ of
this matching and compressing both paths still costs
$\Omega(n^2\delta^C)$ for an absolute constant $C$.

\end{abstract}

\section{Which requests can share a computation?}

A machine computes a list in order, keeping just the last value until the next is ready. A second pass needs the values in a different order. Should the machine store the list, recompute values on demand, or guess intermediate results and verify them later?

In 1982 \href{https://doi.org/10.1145/322344.322354}{Lengauer and Tarjan} conjectured that some request orders force a quadratic lower bound on the product of time and space even with guesses. At \(b=\Theta(\sqrt n)\) pebbles, bit reversal allows \href{https://jakobnordstrom.se/docs/publications/PebblingSurveyTMP.pdf\#page=62}{linear time with guesses} by Nordström\textquotesingle s Theorem 8.7. For random permutations, \href{https://jakobnordstrom.se/docs/publications/CumulativeSpace_ITCS.pdf\#page=10}{Alwen, de Rezende, Nordström and Vinyals, Theorem 8} give cumulative space lower bounds of order \(n^{3/2}\) and \(n^2/b\). Dividing by \(b\) yields only linear time at this budget. We prove that almost every order requires \(\Theta(n^{3/2})\) moves here and determine the optimal time up to constants at every budget from three to \(n\).

How can a guess help? For the request order \(4,1,3,2\), guess the second pass\textquotesingle s result after two steps. Run steps three and four while values two and three are still available. When value four arrives, do step one and verify the guess, provided value one was kept or recovered. Which costs more, remembering a value of the first pass or remembering where the second pass was interrupted?

\textbf{The game.}

Write \([n]=\{1,\ldots,n\}\). Direct two paths of \(n\) vertices from left to right. Upper position \(i\) has an extra parent at lower position \(\pi(i)\), for a permutation \(\pi\) of \([n]\). We call this edge a request. The sink is the last upper vertex. Our indexing inverts the permutation in \href{https://jakobnordstrom.se/docs/publications/PebblingSurveyTMP.pdf\#page=59}{Nordström, Definition 8.2}.

Place a black pebble to compute a value, a white one to guess it. Placing black or removing white requires all parents to carry pebbles of either color. Placing white and removing black are free of prerequisites. Make one placement or removal per move and allow at most one pebble on each vertex. Start empty, visit the sink and discharge every guess. Even a white visit counts. Our upper bounds end with just a black sink pebble.

Write \(T\) for the number of moves, \(S\) for peak occupancy and \(A\) for cumulative space, the sum of occupancies after moves. Thus \(A\le TS\). The player sees the entire input in advance.

\begin{statementblock}{Theorem}{permutation}{Time at every space bound}

With probability \(1-\exp(-\Omega(n))\) over a uniform permutation, every sequential black-white pebbling has \(A=\Omega(n^2)\). Simultaneously for every integer \(3\le b\le n\), the minimum time at peak at most \(b\) is \(\Theta(n^2/b)\). The upper bounds use black pebbles alone.

\end{statementblock}

Since \(A\le TS\), the same permutation forces \(TS\ge c n^2\) for every play, with an absolute \(c>0\). Choosing one such permutation for each sufficiently large \(n\) proves the \href{https://doi.org/10.1145/322344.322354}{Lengauer--Tarjan conjecture} as stated in \href{https://jakobnordstrom.se/docs/publications/PebblingSurveyTMP.pdf\#page=64}{Nordström, Open Problem 4}. Nordström also asked whether a random permutation works. The theorem gives an exponentially small failure probability. We also give a deterministic construction. Writing the list takes \(\Theta(n\log n)\) steps on sequential tapes or \(\Theta(n)\) word operations, matching the output length in each model. The same matching stays quadratically expensive when the player keeps any fixed positive fraction of the requests and closes all the gaps on both paths.

Three black pebbles suffice to finish the computation. Yet even with unlimited space and guesses, every sequential play on the same graphs costs \(\Omega(n^2)\) cumulatively. This answers a question of \href{https://jakobnordstrom.se/docs/publications/CumulativeSpace_ITCS.pdf\#page=17}{Alwen, de Rezende, Nordström and Vinyals, Section 4}.

The upper bound explains the scale. Batch consecutive upper positions in groups of order \(b\). For each group sweep the lower path once, keeping the requested values. Finish that group and erase the temporary work. With \(b\ge 6\) a group of \(\lfloor b/2\rfloor\) leaves room for the current upper value and two places for the sweep. With \(3\le b<6\) sweep only up to the single value needed next. These schedules take \(O(n^2/b)\) moves and \(O(n^2)\) cumulative space for every permutation.

\textbf{Why a fixed schedule is the wrong object to count.}

A player can adapt the batches themselves to the input. For example a guess between steps two and three can bring the requests \(3,2\) ahead of \(4,1\). Every such jump, however, leaves a value present between two checks. A cheap computation admits cuts with few values carried across them. These cuts tell us how much freedom the player actually has to rearrange the requests.

There are two costs. Along the upper row a jump across several cuts pays at each one. On the lower row, work inside a block of time can start far from the source only with help from the boundary. Recording the exact indices of these starts could cost \(\log n\) bits apiece. Instead describe the occupied positions first in a long block and then in its two halves. This lets a shorter block specify where it works relative to the longer one. It will give the whole lower tail of the cost, even for a partial matching chosen by the player.

For example, retain $k$ of the requests in a random matching.
If $k=n^{2/3}$, walking the original paths costs order
$n^{4/3}$ even with the best choice. Closing the gaps in both
rows reduces the cost to order $n$. What helps is the freedom
to replace the lower positions by ranks. The upper gaps alone
cost only their length. The matching schedule uses a theorem
of Suk and Zeng~\cite{sz} on blocks in monotone order.

With several rows, cuts must also force disjoint paths in the
row below. We choose cuts by the cost already forced, so the
same space cannot pay for each descent.

We use the sequential game of Lengauer and Tarjan~\cite{lt,nor},
the parallel rules of Alwen et al.~\cite{adnv} and the projection
of Ben-Sasson and Nordstr\"om~\cite[Lemmas~4.6--4.7]{bn}.

The dispersion argument in~\cite[Lemma~E.4.7]{rezende}
charges groups of requests separately. We show why those
charges alone stop at order $n^{3/2}$. Even knowing the counts
in every aligned dyadic rectangle of area at least $n$ leaves
a factor of order $\sqrt n$ undetermined. We prove this by
comparing bit reversal with a random binary net~\cite{wy}.
Even on these nets, deterministic constant-factor approximation
requires linearly many arbitrary rectangle counts or lookups,
including inverse lookups.
These limits concern the information retained by a proposed
argument. A proof that couples charges across groups using
the whole permutation is outside their scope.

\subsection{Which parts of the argument need randomness?}

For the time-space conjecture it suffices to read the interval
argument and the list count in Theorem~\ref{thm:counting} with
$k=n$. The list count also shows how much a player can save by
choosing the requests. A different consequence of the same cuts
drives Theorem~\ref{thm:stack}. Many requests in a short block
must reach well-separated positions in the row below. This forces
fresh work even if every interface uses the same permutation.

How much dependence can the matching tolerate?
Theorem~\ref{thm:relabeling} lets us prescribe all cycle lengths
before assigning the labels, provided none is one. Each cycle
saves exactly one choice in the exponent of the full lower tail.
For a random pairing the exponent drops from $n$ to $n/2$,
yet the typical cost stays quadratic. One random cycle even
allows each interface to choose its own nonidentity power.

Theorem~\ref{thm:output} gives a deterministic matching in
the time needed to write its list. The proof has three stages.
First we spread requests across scales using the polynomial
code of Guruswami, Umans and Vadhan~\cite{guv} twice with an
affine expander walk~\cite{hlw} in between
(Theorem~\ref{thm:construction}). Next we turn separation
of keys into distance along a path
(Theorem~\ref{thm:deterministic}). Finally monotone
expansion~\cite{by,dw} lets us reuse one small forest in many
orders by sequential scans. The algorithm needs only $n$.
Its constants are very large.

On $V$ vertices the resulting graphs take
time $(\Theta(V/s))^{s-1}$ at their exact minimum space
$3\le s\le c\sqrt V$. The exponent matches the configuration
count~\cite[Observation~8.9]{nor}. The constants inside the
power are uniform even as $s$ grows.

The author also uses the unedited random stack bound in a
companion study of monomial space in algebraic proofs. The two
papers share the spacing and descent argument for that case.
All graph estimates used here are proved below.

\section{How a play orders the requests}\label{sec:1}

\subsection{A check can come after its use}\label{a-check-can-come-after-its-use}

Give each pebble its interval of occupancy. Use a time cell per move with the larger of its two configurations, so the interval includes the removal cell. Mark one event in each interval, the black placement or the white discharge. Every parent is present then. Peak is unchanged and the sum of cell sizes is at most \(2A\) since a removal can charge the preceding configuration.

Return to \(4,1,3,2\). Keep the first three lower values, guess upper position 2 and compute 3 and 4. Erase upper pebble 3 but keep the sink. Compute lower value 4, compute upper position 1 and discharge the guess. Thus the guess at 2 is needed at the very first upper check, although its own event comes last.

Start at a sink interval. At its event retain an interval for each parent. Continue recursively, choosing parents once per retained interval. In a row, following just the row parents gives a \textbf{run}, one interval per consecutive position. Successive intervals meet at the event for the position farther right. The event order may have little to do with the row order.

\subsection{A limit of counting each group separately}\label{a-limit-of-counting-each-group-separately}

Why does it matter that the same intervals meet many cuts? Consider the dispersion argument of \href{https://jakobnordstrom.se/docs/publications/SFdR_PhDthesis.pdf\#page=220}{Alwen et al., Lemma E.4.7, cases 01, 10 and 010}. A group has \(z\) destinations with disjoint incoming subgraphs of sizes \(g_1,\ldots,g_z\). In order of first use, the three local charges for subgraph \(j\) are \(z-j\) for carrying a value to the end, \(j\) for bringing it from the start and \(g_j\) for doing all its work inside. Even if we use the actual sizes and minimize these charges exactly, the resulting guarantee is at most

\[ \sum_{j=1}^z\min\{z-j,j,g_j\}
 \le\min\{z^2,2n\}\le z\sqrt{2n}.\]

Indeed the incoming subgraphs together have at most \(2n\) vertices. We may even mix groups at different scales with nonnegative weights, provided the total weight on each destination is at most one. The weighted sum is still at most \((2n)^{3/2}\). At peak \(S=\lceil\sqrt n\rceil\) the same order holds if at most \(S\) values may be carried at either boundary. Bring everything from the start for \(z\le S\) and do all work inside otherwise.

These are choices in a local minimization. They need not come from one legal play. We will use the requirement that the choices made at consecutive cuts fit the same intervals.

\subsection{The same intervals in a proof}\label{the-same-intervals-in-a-proof}

Print one Horn clause per vertex, saying that its parents together imply it. A source gives a positive unit. Deny the sink by a negative unit. With the full matching this formula has width and occurrence at most three and is minimally unsatisfiable. After removing a vertex rule make that vertex and its descendants false and all other vertices true. Removing the denial allows all true.

Start with no clauses. Download one input clause, add a resolvent of two held clauses or erase one clause per step. Stop at the empty clause. Occupancy counts the distinct variables present after the step. For lower bounds we even allow a step replacing the held clauses by any set of their logical consequences. Downloads remain separate, one at a time.

Give each uninterrupted lifetime of a variable a fresh name. A semantic step remains valid because every variable common to the two configurations keeps its name. The renamed downloads must therefore be inconsistent. Fire their positive Horn rules from no facts, adding a head when its parents have all been added. Some denied copy must fire, since otherwise the fired set would be a model. Choose one first firing per needed copy starting at such a denial. Its event is the download of that copy\textquotesingle s firing rule. The intervals are lifetimes in the actual configurations, with no enlargement. Parents are present at the event even if their own events occur later. All events are distinct downloads.

Now delete all cells except these marked downloads, keeping distinct lifetimes separate. Each retained lifetime still contains its event and every event it had to cover. It is still an interval. Thus even counting occupancy only at downloads suffices for every lower bound below on peak and cumulative variable space. A proof may do arbitrary semantic work between these observations.

Conversely the black schedules propagate units. Download a vertex rule, resolve with its parent units, erase the local work and retain the new unit. No extra variables are needed beyond the parents and the new vertex. Erase units as in the schedule and finish with the denial. Each move costs a bounded number of steps. In particular the time bound in the permutation theorem holds even for the minimum number of downloads.

\subsection{Counting jumps}\label{counting-jumps}

Partition time into consecutive blocks. Label each position of a run by the block containing its event. In the example put one upper check in each block, in time order.

\[\begin{array}{r c|c|c|c}
 \text{check number} & 1 & 2 & 3 & 4\\
 \text{lower value needed} & 3 & 2 & 4 & 1\\ \hline
 \text{upper }1 & & & \bullet & \rule[.22em]{1.5em}{.06em}\\
 \text{upper }2 & \rule[.22em]{1.5em}{.06em} & \rule[.22em]{1.5em}{.06em} & \rule[.22em]{1.5em}{.06em} & \bigcirc\\
 \text{upper }3 & \bullet & \rule[.22em]{1.5em}{.06em} & &\\
 \text{upper }4 & & \bullet & \rule[.22em]{1.5em}{.06em} & \rule[.22em]{1.5em}{.06em}
\end{array}\]

Each column shows the upper path at one check. A filled dot marks black placement, an open dot white discharge and a line a pebble still held. Read the dots in path order. The labels \(3,4,1,2\) have total variation \(1+3+1=5\). The backward jump alone forces three crossings by the guess at position 2. The sink stays for two further crossings, giving seven in all on the upper path. Removing the middle cut saves two crossings but reduces the variation by only one.

In general the interval at \(i\) contains both its own event and the event at \(i+1\), whichever comes first. The sum of absolute changes along the run is at most the number of interval crossings in its row, counting a long interval once for each cut crossed. This also bounds the variation along any subsequence by the triangle inequality.

On the other row, consider all positions occupied by retained intervals anywhere in a block. Suppose \(c\) lower intervals cross its two boundaries, counting both crossings if necessary. If \(m\) lower events occur inside, at most \(m+c\) distinct lower positions occur. An interval without its event in the block must cross a boundary. Moreover the occupied positions form at most \(1+c\) stretches of consecutive indices. Indeed, if the first index of a stretch exceeds one, its predecessor is absent throughout the block. A check of that first index must be outside, again costing a boundary crossing. On the whole time axis the occupied positions therefore form a prefix.

\section{How many matchings admit a cheap play?}\label{sec:2}

What if the player can discard the expensive requests? Fix \(1\le k\le n\). We retain \(k\) entries of the permutation in their original order. There are two independent choices.

\begin{itemize}
\tightlist
\item
  \textbf{Who selects the entries?} Fix their positions before sampling, or let the player select them afterwards.
\item
  \textbf{Which lower path must we walk?} Keep the original values in \([n]\), or replace them by their relative ranks in \([k]\). In the latter case the unused lower vertices disappear and we join the survivors into a path.
\end{itemize}

Place the requests in order on an upper path of any length \(k\le h\le n\). The other \(h-k\) vertices have no request. We may even choose the gaps after seeing the permutation. The goal remains the last upper vertex. For example, retaining the first and last requests of \(4,1,3,2\) yields \(4,2\) in original positions and \(2,1\) in ranks.

\begin{statementblock}{Theorem}{counting}{Counting cheap matchings}

Write \(A\) for the minimum cumulative space in sequential black-white pebbling or in Horn refutation with variable space, minimizing also over any choices allowed to the player. Let \(j\) count the freedoms granted to the player. Add one for choosing the requests after seeing the matching and one for replacing lower positions by ranks. Set

\[              L_0=kn(k/n)^j,\quad j\in\{0,1,2\}.\]

For absolute constants \(c,C>0\), in every case,

\[ \left(\frac{ca}{L_0}\right)^k\le\Pr(A\le a)
     \le\left(\frac{Ca}{L_0}\right)^k
                        \qquad(Ch\le a\le L_0).\]

At each \(k\), except with probability \(\exp(-\Omega(k))\), \(A=\Theta(h+L_0)\) uniformly over \(h\) and all gap patterns. The cost upper bounds hold on \textbf{every} permutation at constant peak. The probability upper bounds allow the player to optimize the gaps. The reverse bounds work for every placement of those gaps.

Each freedom saves the same factor \(n/k\) in the matching cost. The four cases thus have only three scales. With no freedom the scale is \(kn\), with either one it is \(k^2\), and with both it is \(k^3/n\). The upper path still costs \(h\). In particular, with probability \(1-\exp(-\Omega(\sqrt n))\), simultaneously for all \(k\), the best choice of requests costs \(\Theta(n+k^2)\) on the original paths and \(\Theta(k+k^3/n)\) after closing all gaps. At \(k=n\) the probability upper bound at a small multiple of \(n^2\) gives the permutation theorem.

\end{statementblock}

\begin{namedproof}{Theorem}{counting}{Proof}

\subsection{Describing just the requested values}\label{describing-just-the-requested-values}

Fix the \(k\) requests in their upper order, allowing arbitrary upper gaps. We show that at most \((Ca/k)^k\) ordered lists of requested lower values admit cost at most \(a\), for \(a\ge k\). This count even allows repetitions. The upper run is complete, including positions with no request. At each retained position record the block label of its event. We want only \(O(k)\) bits for these labels and for one list of candidate lower values per block. The choices left inside the lists will give the factor \((a/k)^k\).

We give the calculation also for the parallel black game, where many black placements and removals are allowed per round, all placements requiring their parents in the old configuration. Here each time cell contains the union of the old and new sets. Its total load over time is at most \(2A\). A retained interval has its event at placement. Several lower events can share a cell, but upper events in the chosen run have strictly increasing times because only black pebbles are allowed. The parallel calculation will thus still have at most one chosen upper event per cell. In this case the list count will be \((C(a/k)^2)^k\).

\textbf{A hierarchy of cuts.} Drop cells containing no retained interval, keeping the individual lifetimes separate. At most \(2a\) cells remain. Let \(L=\lceil a/k\rceil\). At level \(h\) cut the time axis every \(2^hL\) cells. Use levels \(0\le h\le H\), where \(H=\lceil\log_2(2k)\rceil\). Make all the grids nested by using one common random integer shift modulo \(2^HL\). Adjoin a root consisting of the entire time axis. At each level keep only the blocks meeting the axis and clip at its ends. Retain unary nodes so that all leaves have the same depth. There are at most two children per node, and \(O(k)\) nodes since level \(h\) has at most \(2k/2^h+2\) blocks.

A cut after a cell charges at most that cell\textquotesingle s occupancy. The expected total number of crossings, counting a cut once for every level where it appears, is at most

\[            \sum_{h=0}^H\frac{2a}{2^h L}\le4k .\]

Fix a shift achieving this bound. The ordered tree needs \(O(k)\) bits by recording child counts in preorder. Write \(c_v\) for the lower crossings at the two ends of block \(v\). They sum to at most \(8k\), so unary notation suffices for all these numbers. The labels of the \(k\) requests at the finest level also take \(O(k)\) bits. Give the first label, then signed jumps whose absolute values sum to at most \(4k\) by the upper run. The shift and the cut times need never be sent.

\textbf{How much room to allocate.} Let \(m_v\) be the number of lower events in a leaf \(v\). Give it a positive initial allowance

\[ E_v=L+c_v+z_v,\qquad
 z_v=
 \begin{cases}
   0 &\text{in the sequential games},\\
   L\lfloor m_v/L\rfloor &\text{for parallel black}.
 \end{cases}\]

In the sequential games \(m_v\le L\). In both cases \(E_v\) bounds the number of lower positions occupied in the leaf. For parallel black the integers \(z_v/L\) take \(O(k)\) bits altogether since \(\sum_v m_v\le 2a\). For an internal node use the sum of its children\textquotesingle s allowances. This bounds its occupied set by union. In particular \(E_v\ge1+c_v\) there as well, because external crossings are counted at the extreme leaves.

A small child might sit inside a parent with a much larger allowance. To describe it cheaply let the parent pass down a quarter of its allowance as a minimum. Starting with \(R_{\rm root}=E_{\rm root}\), use

\[              R_v=\max\{E_v,R_{\rm parent}/4\}.\]

The factor four will let the excess shrink even after summing over the two children.

\textbf{Coding a child.} We maintain a sorted list of at most \(5R_v\) lower indices containing every occupied position in block \(v\). The root needs no bits since its set is a prefix. Use the first \(\min(n,E_{\rm root})\) indices. Given a parent\textquotesingle s list, split it into bins of \(\lceil R_v/(1+c_v)\rceil\) entries, with the last bin possibly shorter. Give one bit for each bin to say whether it meets the child\textquotesingle s occupied set. The list for \(v\) consists of the selected bins. There are at most \(20(1+c_v)+1\) bits since the parent\textquotesingle s list has size at most \(20R_v\).

For example, split a list of twelve entries into bins of three. If the child occupies entries \(1,2,8,9,10\), the message \(1011\) tells the decoder to keep nine entries, four of them unused. Shift the last stretch to \(7,8,9\). The message becomes \(1010\) and only entry 3 goes unused.

The occupied set is still a union of at most \(1+c_v\) stretches in the sorted parent list. Only two bins per stretch can add unoccupied indices. The size of the new list is at most

\[  E_v+2(1+c_v)\left\lceil\frac{R_v}{1+c_v}\right\rceil
                \le 5R_v .\]

This closes the recursion. The tree and all lists together cost \(O(k)\) bits before specifying the requests.

\textbf{The last choices.} Write \(s_v\) for the number of requests in leaf \(v\). Then \(s_v\le L\) and \(\sum_v s_v=k\). To see why passing down extra room was affordable, consider the ancestor \(h\) edges above a leaf. It has at most \(2^h\) leaves, so the \(L\) terms of its allowance contribute at most \(L/2^h\) after multiplication by \(4^{-h}\). The other terms can be shared by at most \(2^h\) leaves, each of weight \(s_v\le L\). Bounding the maximum defining \(R_v\) by the sum over ancestors gives

\[ \sum_{v\ {\rm leaf}}s_vR_v
 \le \sum_{h\ge0}2^{-h}
       \left(kL+L\sum_{v\ {\rm leaf}}(c_v+z_v)\right).\]

This is \(O(kL)\) in the sequential games and \(O(kL^2)\) for parallel black. Given the description, the number of lists of requested values is at most

\[ \prod_{v\ {\rm leaf}}(5R_v)^{s_v}
 \le \left(\frac5k\sum_{v\ {\rm leaf}}s_v R_v\right)^k .\]

The \(2^{O(k)}\) possible descriptions are absorbed by the absolute constant in either list count. No probability was conditioned on a schedule chosen by the player.

\subsection{Where the two savings come from}\label{where-the-two-savings-come-from}

For fixed positions the list of lower values is uniform over \((n)_k=n(n-1)\cdots(n-k+1)\) possibilities. Replacing values by ranks gives \(k!\) possibilities. The list bound therefore gives both fixed-position bounds by division, using \((n)_k^{1/k}\ge(n!)^{1/n}\ge n/e\). Choosing positions costs at most \(\binom nk\le(en/k)^k\), accounting for the other factor of \(n/k\) in the scale. The bound counts \textbf{all} gap patterns together. The decoder only needs labels at requested vertices and their variation cannot increase upon passing to a subsequence.

Every computation pays at least \(h\) on the upper path. Thus the probability upper bound, valid for all \(a\ge h\), gives the cost lower bound at a sufficiently small multiple of \(L_0\), uniformly in \(h\) since the same list count works for all lengths at once. For the two simultaneous conclusions sum over \(k\ge\sqrt n\). At smaller \(k\) the upper path alone gives the required lower bound.

Here is the schedule used in the other direction. If the \(k\) ranks come in consecutive groups of size at most \(s\) and each group requests its corresponding interval of ranks, keep a checkpoint just before the current interval. Sweep from it to each requested value in turn and advance the checkpoint when the group is finished. Start at the source in the first group. This costs \(O(h+ks)\) at constant peak, including steps across the upper gaps. The same bound holds for the unit proofs.

\subsection{Why the cost upper bounds hold on every permutation}\label{why-the-cost-upper-bounds-hold-on-every-permutation}

For fixed requests sweep from the source each time. For chosen requests in original positions select the requests for values \(1,\ldots,k\) and recompute each from the source. This gives three of the four upper bounds. For the fourth we must find groups small enough that \(s=O(1+k^2/n)\). The groups may also come in reverse order.

Indeed, for decreasing groups work backwards on the upper path, so that the lower checkpoints again move forward. Guess the upper predecessor in white before checking the current vertex. At the sink place black and keep it. At each earlier vertex discharge the current white guess, omitting the predecessor guess at the first vertex. For the Horn proof start from the negative sink unit. Resolve it against its rule and the requested lower unit, when required, to get the negative predecessor unit. Continue back to the empty clause. Either orientation costs only constant space.

By \href{https://arxiv.org/pdf/2112.01750v3\#page=1}{Suk and Zeng, Theorem 1.1}, if \(n>(m-1)^2\), every permutation contains \(m\) successive blocks of a subsequence, each of size at least \(c_0 n/m^2\), with every comparison between blocks in one orientation. Take \(0<c_0\le1\). For \(k\le\sqrt n\) take \(m=k\) and one entry per block. Otherwise take \(m=\max\{1,\lfloor c_0 n/(2k)\rfloor\}\). If \(m=1\) use one group of size \(k=O(k^2/n)\). Otherwise \(m\le\sqrt n\) and the available size is at least \(2k/m\). Choose \(k\) entries as evenly as possible, at most \(\lceil k/m\rceil\) per block. Passing to relative ranks turns the blocks into consecutive intervals. This proves the last upper bound.

\subsection{How often can one do better?}\label{how-often-can-one-do-better}

For a fixed set of positions let \(N=n\) for values and \(N=k\) for ranks. Use \(r=\lfloor a/(C_0 k)\rfloor\) with \(C_0\) a large absolute constant. We can assume \(a\ge 2C_0 h\), so \(1\le r\le N\). For \(r\le k\) divide the requests and the first \(k\) lower indices into \(\lceil k/r\rceil\) corresponding groups of nearly equal sizes \(u_j\). Any bijections within the groups work. By convexity of \(u\log u\) this gives

\[ \prod_j u_j!\ \ge\ \prod_j(u_j/e)^{u_j}\ \ge\ (r/(2e))^k\]

lists. If \(r>k\), any injection into the first \(r\) positions works by sweeping from the source. There are at least \((r/e)^k\) such injections. Both schedules cost \(O(h+kr)\le a\) by choice of constants. Divide by \((N)_k\le N^k\). For chosen requests in original positions retain the first \(k\) lower values. Their relative order is uniform, so the same argument works with \(N=k\).

\textbf{Chosen requests in ranks.} Generate the permutation by ranking \(n\) independent uniform points of \([0,1]\) in their order of arrival. Split time into \(m\) consecutive groups of nearly equal size and the unit interval into \(m\) equal bins. Call a point a hit if it lands in the bin of its own group. The hit indicators are independent with probability \(1/m\). After closing the gaps each group of hits requests exactly the corresponding group of lower ranks. The auxiliary real values only prove existence. The player chooses a subset of the ranked permutation.

Take \(m=\lceil Dk^2/a\rceil\) with \(D\) a large absolute constant. Since \(Ch\le a\le k^3/n\), taking \(C\) large enough gives \(2\le m\le k\) and \(n/m\le k\). Split \(k\) as evenly as possible into counts \(u_j\), giving the larger counts to the longer groups. Thus \(u_j\le n_j\) for group lengths \(n_j\), and \(u_j\le 2k/m\). Exactly these counts cost \(O(h+k^2/m)\le a\) by choice of \(D\) and then \(C\). Their probability is

\[ (1-1/m)^{n-k}\prod_{j=1}^m\binom{n_j}{u_j}m^{-u_j}
 \ \ge\ e^{-2k}\left(\frac{n}{4km}\right)^k .\]

Indeed \(n_j\ge n/(2m)\) and \(\binom{N}{u}\ge(N/u)^u\). Since \(m\le2Dk^2/a\), this gives the last probability bound.\end{namedproof}

\subsection{What all the dyadic counts miss}\label{what-all-the-dyadic-counts-miss}

How much information about a matching suffices to price it? Take \(n=2^m\) and index both rows from zero. A dyadic interval is a block of \(2^j\) consecutive positions starting at a multiple of \(2^j\). Call a permutation a \textbf{net} if every dyadic rectangle of area \(n\) in the two rows contains exactly one matching point. This is the binary \((0,m,2)\)-net condition. Every such permutation has exactly the same counts in \textbf{all} dyadic rectangles of area at least \(n\), by subdivision.

\begin{statementblock}{Theorem}{net}{Identical dyadic counts}

Every net costs \(\Omega(n^{3/2})\) in sequential black-white cumulative space. Bit reversal attains this order. Yet for a uniformly random net the minimum cost \(A\) satisfies

\[  (ca/n^2)^{n/2}\le\Pr(A\le a)\le(Ca/n^2)^{n/2}
              \quad (C n^{3/2}\le a\le n^2)\]

for absolute \(c,C>0\). Thus no function of all those counts can approximate the cost within a constant factor.

\prooflink{net}{Proof}\end{statementblock}

Even one further level would distinguish every permutation in this family. Inside the rectangle for an aligned pair of adjacent inputs and one output half, the count is one. Counts at area \(n/2\) specify which input it uses. Recursively, once the input assigned to each output prefix in each aligned group is known, the next bit is determined by the two subrectangles obtained by halving the output interval. The obstruction is exactly at the stated resolution.

\begin{namedproof}{Theorem}{net}{Proof}

\textbf{The minimum.} Let \(b=2^{\lfloor m/2\rfloor}\). Each group of \(b\) successive aligned upper positions requests one point from each lower interval of length \(n/b\). Take every other lower interval, starting with the second. The \(z=b/2\) requested positions end disjoint stretches of \(b\) positions. We may assume \(b\ge8\), since bounded sizes cost at least \(n\).

The retained upper lifetimes in a group have connected union in time, since neighbors meet. At each selected upper event trace the lower lifetimes back along its stretch. Their union too is an interval. If it stays inside the group\textquotesingle s time interval, charge one upper occupancy at each of the \(b\) lower events. Otherwise it reaches a boundary. Charge a lower occupancy at every selected upper event between its use and that boundary, including its use. At the \(j\)th selected event in time order this gives at least \(\min\{b,j,z+1-j\}\) charges. Within a group the stretches are disjoint. Between groups the first charges use different upper positions and the second use different event times. Thus summing costs \(\Omega(b^2)\) per group without double counting. The cell bound \(2A\) gives the result. This is the dispersion argument at a single scale.

\textbf{The random net.} We use the recursive description of \href{https://arxiv.org/pdf/1207.4382v2\#page=8}{Wei and Yi, Lemma 3.3}. For each aligned adjacent input pair flip an independent fair coin to send one member to each output half. Within each half independently apply the construction recursively, taking the pair numbers in order as inputs. Every net decomposes uniquely this way, since dyadic input intervals of length at least two are unions of pairs. Conversely the construction meets every rectangle requirement, including the singleton inputs. So it samples uniformly.

For arbitrary sets \(A_i\) of allowed outputs, we claim

\[       \Pr[\pi(i)\in A_i\text{ for all }i]
                \le\prod_i (|A_i|/n)^{1/2}.\]

This is immediate for one input. Apply induction in both halves conditional on the coins. For one input pair let \(a_0,a_1\) and \(b_0,b_1\) be the fractions of each output half allowed for the two inputs respectively. Averaging the two possibilities contributes at most

\[ \frac{\sqrt{a_0 b_1}+\sqrt{a_1 b_0}}2
 \le \sqrt{\frac{a_0+a_1}2\,\frac{b_0+b_1}2}.\]

Independence across pairs proves the claim. The exponent cannot increase, since prescribing a single net fixes \(mn/2\) fair bits.

For a cheap play the tree, labels and covers above give one of \(2^{O(n)}\) descriptions. Each prescribes lists with \(\prod_i |A_i|\le(Ca/n)^n\). Apply the last probability bound to each description and sum. This gives the probability upper bound even though requests are dependent.

\textbf{The price of synchronizing the columns.} Fix \(s\) levels of the coins to send every input to the output prefix obtained by reversing its last \(s\) bits. This costs \(sn/2\) bits. Put \(r=2^s\le b\). Write the upper path as \(n/r\) rows of length \(r\). Each column requests exactly one entire lower interval of length \(n/r\), in some order.

Guess the upper value at the end of every row except the last. These guesses let us process the rows one column at a time. First sweep the lower path to leave checkpoints immediately before the \(r\) intervals, omitting the source boundary. For each column compute and store its entire interval from the checkpoint, reusing the last value if it is itself a checkpoint. Advance every upper row one step and erase only temporary values. At the last column discharge the guesses instead of placing black pebbles at the guessed positions, and place black at the sink. For \(r=1\) use the ordinary full sweep. The time is \(O(n)\) and peak is \(O(r+n/r)\), so \(A\le C_0 n^2/r\).

Bit reversal belongs to this event at \(r=b\) and is a net because complementary prefixes fix all input bits. For general \(a\) take the least power of two \(r\ge C_0 n^2/a\), increasing \(C_0\) to at least one. The assumed lower limit on \(a\) ensures \(r\le b\). The event has probability \(r^{-n/2}\), giving the matching lower estimate.\end{namedproof}

\subsection{How many rectangle queries suffice?}\label{how-many-rectangle-queries-suffice}

Suppose a deterministic algorithm knows that its input is a net. Allow a query to count the points in any axis-aligned rectangle or to look up the permutation or its inverse at one position. Even unlimited computation between queries does not remove the need to read a linear amount of information.

\begin{statementblock}{Theorem}{queries}{Deterministic query complexity}

Approximating cumulative space within any fixed factor requires \(\Theta(n)\) queries in the worst case. More precisely, some transcript of \(q\) queries is consistent both with cost \(\Omega(n^2)\) and with cost \(O(n^{3/2}+nq)\).

\end{statementblock}

\begin{namedproof}{Theorem}{queries}{Proof}

\textbf{Following a hard input.} The upper bound reads the permutation. One can then minimize over paths in the finite graph of pebble configurations. For the lower bound run the algorithm on a net of cost \(\Omega(n^2)\), which exists by the probability estimate above. A lookup in either direction reads at most one coin per level of the recursion. So does a prefix count in \([0,x)\times[0,y)\). Indeed in each output half the first \(x\) inputs induce an initial segment of pair numbers. If \(x\) is odd one coin decides which half gets the extra member. Add the count of any fully included half and recurse only in a partially included half. Inclusion-exclusion therefore uses at most four coins per level for any rectangle.

Retain all coins read and set every other coin to its value for bit reversal. This keeps the transcript unchanged, including the choice of each next query. Put \(s=\lfloor m/2\rfloor\) and \(r=2^s\). For upper position \(i\) write \(c_i=i\bmod r\) and let \(t_i\) be the integer obtained by reversing the first \(s\) bits of its lower request, starting at the most significant bit. Under bit reversal \(t_i=c_i\). At level \(j\) of the new net, each pair consists of two representatives of consecutive aligned blocks of size \(2^{j-1}\). With the default coin the output bit equals bit \(j\) of the input counted from the right, regardless of earlier routing. Each retained coin can thus cause disagreement on at most two inputs at this level. Hence

\[   \sum_i |t_i-c_i|\le 8q\sum_{j=1}^s 2^{j-1}=8q(r-1).\]

Process batches in increasing order of \(t_i\), visiting the upper positions in each batch in path order. One batch uses one entire lower interval of length \(n/r\). Sweep once to leave checkpoints as before, then load that interval for the batch. For each upper edge whose predecessor comes first, keep its black value until use. Otherwise guess that predecessor just before use and discharge it at its own turn. Keep the sink if reached early. Every upper vertex has only one successor on its path, so these instructions are consistent.

Each batch costs \(O(n/r)\) moves including cleanup. Lower occupancy costs \(O(n^{3/2})\) overall including initialization. An upper value can be present in at most \(1+|t_{i+1}-t_i|\) batches, apart from the sink. As the sequence \(c_i\) has total variation at most \(2n\), the total number of such incidences, including the sink, is

\[  O\left(n+r+\sum_{i=0}^{n-2}|t_{i+1}-t_i|\right)=O(n+qr).\]

Multiplying by the maximum batch time proves the claimed completion bound. For a fixed approximation factor the two costs must be within the square of that factor of one another. This forces \(q=\Omega(n)\).\end{namedproof}

\section{Reusing one permutation at every depth}\label{sec:3}

Stack \(d\ge2\) rows, each a path on \([n]\), numbered from the bottom up. At every interface use the same permutation to specify the requests from the higher row to the one below it. The goal is the last vertex of the top row. Before play the requests at up to \(cn\) positions per interface may be deleted or redirected to arbitrary positions of the preceding row. Repeated requests are allowed. The choices may differ between interfaces. They may depend on the permutation. The Horn rules use the resulting parents. Minimality and the occurrence bound above refer only to the unmodified graph.

\begin{statementblock}{Theorem}{stack}{One permutation at every depth}

There is an absolute \(c>0\) such that, except with probability \(\exp(-\Omega(n))\), the following bounds hold simultaneously at every depth and for all these changes. They apply to sequential black-white pebbling and to Horn refutation in variable space.

\begin{itemize}
\tightlist
\item
  Minimum cumulative space is \(\Theta(dn^2)\).
\item
  At fixed \(d\) and peak bound \(d+1\le b\le n\), minimum time is \(\Theta_d(n^d/b^{d-1})\). In resolution even the minimum number of downloads has this order.
\item
  The minimum peak is exactly \(d+1\) for \(2\le d\le cn\). For \(d+1\le b\le cn\) the time and download bounds are \(n(\Theta(dn/b))^{d-1}\) with absolute constants inside the power.
\end{itemize}

\end{statementblock}

\href{https://jakobnordstrom.se/docs/publications/CumulativeSpace_ITCS.pdf\#page=11}{Alwen et al., Theorems 9 and 10} analyze stacks of bit reversals. There the black-white trade-off at fixed depth in the range \(d+1\le b\le\sqrt n\) has denominator \(b^{2d-2}\). The larger cost here comes from the amount of work that must be repeated on each descent. Independence between interfaces plays no role.

\subsection{A block must contain a long piece of the row below}\label{a-block-must-contain-a-long-piece-of-the-row-below}

The list count already forces a large bill for two rows. To repeat the argument we need to locate the work that generated this bill. Suppose a block contains \(s\) upper requests. We would like many of their images to be spaced at distances of order \(n/s\). Each would then come with its own stretch of predecessors in the lower row. A simultaneous spacing estimate makes this true for enough blocks, even when the upper work consists of several short runs.

For several runs we will also retain a guard per run. This is the row predecessor interval covering the run\textquotesingle s first event and reaching a designated end of the time window, the same end for all runs. Require distinct guards, different from the intervals paying for internal changes. Number the blocks from this end. The first label minus one of each run can now be added to the variation bill, paid by its guard.

\begin{statementblock}{Lemma}{spacing}{Uniform spacing}

Set \(\alpha=10^{-5}\) and \(c=10^{-10}\). Select \(m\ge\alpha n\) positions in \(r\le cn\) disjoint nonempty index runs. Label them by \(1,\ldots,h\), using every label. Suppose that within-run absolute changes plus the initial offsets just described total at most \(m/250\). When \(r=1\) omit the initial offset. For label \(j\) of size \(s_j\) put

\[ L_j=\max(1,\lfloor n/(512s_j)\rfloor).\]

With probability \(1-\exp(-\Omega(n))\), \textbf{for every such choice} one can select at least \(m/3\) positions whose images within each label are at least \(L_j\) and pairwise at distance at least \(L_j\). No separation between labels is required.

\end{statementblock}

\begin{namedproof}{Lemma}{spacing}{Proof}

Indeed freeze the runs and labels. Expose the images of the first \(\lfloor m/2\rfloor\) chosen positions in increasing position order. Reject an image below \(L_j\) or at distance less than \(L_j\) from any earlier image of the same label. For \(L_j=1\) there are no rejections. Otherwise at most \(3s_j L_j\) values are forbidden among at least \(n/2\) remaining. Even conditional on everything revealed, rejection has probability at most \(6/512\). The chance of at least \(m/8\) rejections is at most

\[             2^{m/2}(6/512)^{m/8}< e^{-0.20m}\]

by specifying rejection positions. Fewer rejections suffice for all large \(n\).

For fixed \(m,r,h\) the weakly ordered endpoints have at most \(\binom{n+2r}{2r}\le e^{0.01m}\) choices by the constants above. For a single run choose the first label freely in at most \(n\) ways. Otherwise encode each initial offset as one more jump. There are at most \(m\) jumps. With \(u=\lfloor m/250\rfloor\) the magnitudes and signs have at most \(\binom{m+u}{u}2^u\le e^{0.04m}\) choices by stars and bars, since at most \(u\) changes are nonzero. Summing over the three integers proves the assertion. This order of quantifiers is essential. The schedule can know the permutation in advance.\end{namedproof}

\subsection{Turning spacing into new runs}\label{turning-spacing-into-new-runs}

Take such runs in row \(j+1\) in a window partitioned into consecutive blocks. Suppose the intervals of rows \(j,j+1\) together cross the internal cuts at most \(cn\) times in total, and at either outer boundary at most \(cn\) intervals of row \(j\) cross. Require the guards for multiple runs. Compress unused labels in order but retain the original time blocks. Since \(cn\le m/250\), the spacing lemma applies.

Discard selected positions whose request changed or disappeared, losing at most \(cn\) positions. For each remaining one start with the interval of its requested parent in row \(j\). Follow row parents there until we have \(L\) consecutive intervals, with \(L\) the separation for this block. All \(L\) positions exist. These paths for one block have disjoint printed positions. Each path has connected time span meeting the block at the request. If any of its intervals sticks out, charge the path to a crossing of one of the two immediately bordering cuts. Each crossing interval can spoil at most one path on either side of its cut. Every unspoiled path supplies \(L\) distinct events inside the block.

At least \(m/3-5cn>m/4\) paths lie wholly inside their blocks. Thus some block with \(s\) labelled positions retains at least \(s/4\) such paths, covering at least \((s/4)L\ge n/4096\) distinct positions.

\textbf{The next runs.} Continue each of these paths backwards until position one or just before the first interval not contained in the block. Such an omitted predecessor crosses a boundary because it meets the first interval kept. Classify by the boundary it crosses, choosing one in a tie, or by reaching position one. One class covers at least \(n/12288\) distinct positions. For the source class take its longest path, giving one run. For a boundary class there are at most \(cn\) starts since a start is the successor of a crossing position. Keep one longest path per start.

Discard printed segments contained in others. Sort by starts. Ends now increase strictly. Trim the \textbf{end} of each segment to just before the next start if they overlap. This preserves the union and retains each start with its own guard. Guards are distinct by position. No guard pays for an internal jump, since all retained intervals are inside the block and each guard leaves it. The chosen runs therefore cover at least \(\alpha n\) positions and meet the same requirements in the new window. Between their first and last events some interval of their row is always present. For a single run this is connectivity. Otherwise the unions of paths and guards all reach the same boundary cell.

\subsection{Why the price repeats}\label{why-the-price-repeats}

Let \(a_i(t)\) count row-\(i\) intervals in cell \(t\) and put \(g_i(t)=a_i(t)+a_{i+1}(t)\). Set \(\gamma=c/8\). We claim that for peak at most \(cn\),

\[ \sum_{t\text{ a bottom event}}\ \prod_{i=1}^{d-1}g_i(t)
              \ \ge\ \alpha n(\gamma n)^{d-1}.\]

Here bottom means row one. The bound for two rows needs \textbf{no peak assumption}. In particular we may ignore occupancy at every step except a bottom check. For white discharge count the larger cell, including the pebble being removed. For resolution count the variables held just after the corresponding bottom rule download.

Prove this for \(d\) replaced by \(j\) with the sum restricted to a window containing the events of the specified row-\(j\) runs. These cover at least \(\alpha n\) distinct positions in at most \(cn\) runs. Require the guards for multiple runs. Start with a complete run of the last row. Shrink each window to the span of its specified events. This preserves the guards. An interval reaching from an old boundary to a first event reaches the new boundary too. Throughout this span a row-\(j\) interval is present by connectivity as above. We may use just events, rather than requiring the intervals to lie wholly inside this shortened span.

At \(j=1\) count the specified events. For \(j>1\) give each bottom event weight \(w(t)=\prod_{i=1}^{j-2}g_i(t)\), with empty product one. Write \(M=\alpha n(\gamma n)^{j-2}\). Suppose the sum of \(w(t)g_{j-1}(t)\) is below \(\gamma n M\).

\textbf{Cut cheaply.} Isolate each event of weight at least \(M/2\) by cuts immediately before and after its cell, where available. Its two cuts cost at most \(2g_{j-1}(t)\le4w(t)g_{j-1}(t)/M\) crossings in the two rows. In each remaining stretch form the running sum of the other weights. Choose a uniform offset modulo \(M/2\). Cut after a cell whenever the running sum crosses a translated multiple of \(M/2\). This has probability \(2w(t)/M\) at each such event. Intervals crossing that cut are present at \(t\). Some choice therefore has total internal cost below \(4\gamma n<cn\). Each nonisolated block has weight below \(M\). Before its last weighted event it has accumulated at most \(M/2\), and that event adds less than \(M/2\). Isolated heavy cells contain no row-\(j\) event since each time has at most one event.

Apply the preceding block argument to rows \(j-1,j\). The outer cuts fit by the peak bound. For the two-row unrestricted case take the \textbf{whole} time axis instead of shrinking at the top, so that there are no outer crossings. Some block with row-\(j\) events supplies the next runs in row \(j-1\). Induction there gives weight at least \(M\), a contradiction. For the unrestricted two-row case only the base case is invoked.

Even with the edited requests, each row contains a run of length at least \(\alpha n\). Indeed start with the complete top run and apply the construction with one block spanning the entire time axis. No interval crosses a boundary, so in the next row we obtain a run starting at the source. Repeat. Now apply the unrestricted two-row proof at each interface to its upper run, ignoring edges entering its lower row from below. Adding gives cumulative space \(\Omega(dn^2)\), since each row is counted at most twice. Keeping just two successive rows and computing forwards matches it. In resolution propagate units and erase spent clauses.

\textbf{The same places cannot fund all levels.} At peak \(b\le cn\), the sum of the \(d-1\) factors at one event is at most \(2b\). By the arithmetic-geometric mean inequality the number of bottom events is at least

\[           \alpha n\left(\frac{\gamma n(d-1)}{2b}\right)^{d-1}.\]

Moreover \(b\ge d+1\). Indeed, recursively use the block argument with just one block at each level, clipping to the span of chosen events. At each descent a higher row occupies one place throughout the next window. At row two some chosen position is neither first nor edited, since \(\alpha n>cn+1\). It needs three simultaneous places. Thus all \(d-2\) higher places and these three are needed at once.

\subsection{Matching schedules}\label{matching-schedules}

Compute the last row forward, retaining its latest value while obtaining any required value in the preceding row by the same procedure on a prefix. The first row takes two places. Each additional row needs one more, including the three simultaneous names at a binary join. In resolution download the rule, resolve against both units and erase local work. This gives peak \(d+1\).

For larger budgets group each row sweep into batches of at most \(q\) consecutive positions. For each batch run one sweep of the preceding row, keeping its requested units as they become available. A repeated request shares a single unit until its last use. While producing them, earlier calls can retain their partial outputs. Across the stack at most \(dq\) such requested outputs, \(d\) current row heads and three local places suffice. The bottom sweep costs \(O(n)\) and at each level there are at most \(\lceil n/q\rceil\) preceding sweeps and \(O(n)\) other moves, including erasures. For \(b\ge 8d\) take \(q=\lfloor b/(4d)\rfloor\). For smaller feasible peaks use the single-request schedule. For \(b\le n\) the resulting upper bound is \(n(Cdn/b)^{d-1}\) for an absolute \(C\), by summing the sweep counts, using \(q\ge b/(8d)\) in the batch case. At fixed depth the lower bound for \(b>cn\) follows from visiting the entire top row. For growing depth the bounds at small peak match only up to an exponential factor in depth.

\textbf{Scope.} The peak restriction on the product matters. With four rows one may compute and store all bottom values before touching the other rows. Every bottom event then has zero third factor. The two-row cumulative argument survives.

\section{Parallel moves}\label{sec:4}

Fix an integer \(q\ge1\). Allow at most \(q\) applications of the pebble rules per round. In \href{https://jakobnordstrom.se/docs/publications/CumulativeSpace_ITCS.pdf\#page=7}{Alwen et al., Definition 1}, parents needed for a black placement or a white discharge must be occupied both before and after the round. Replacing white by black at one vertex counts as two applications. All bounds below also hold if parents need only be present before the round. We prove lower bounds with this relaxation and use the stricter rule in all constructions. Count peak and cumulative space after rounds. A final removal takes a black sink to the empty configuration at no cumulative cost if that convention is desired.

Return to two full rows. Fix an integer peak budget \(3\le b\le n\) and put \(r=\min(q,b)\). Each limit on a schedule restricts the size of a group of requests that can be handled together. What happens if we impose all the limits at once?

\begin{statementblock}{Theorem}{parallel}{The price of simultaneous moves}

Write \(E\) for the event that one play at peak at most \(b\) uses at most \(t\) rounds and cumulative space at most \(a\). Define

\[ U_0=\min\{n,ar/n,brt/n\},\qquad
 U_1=\min\{U_0,(a/n)^2\}.\]

For absolute constants \(c,C>0\) and \(a\ge Cn\),

\[                 (cU_i/n)^n\le\Pr(E)\le(CU_i/n)^n\]

with \(i=0\) if guesses are allowed and \(t\ge Cn/r\), and \(i=1\) for black alone and \(t\ge Cn\). With probability \(1-\exp(-\Omega(n))\), the optimal orders hold simultaneously for all \(b,q\). Write the two costs as an ordered pair (rounds, cumulative space). Up to absolute factors they are

\[\begin{aligned}
  \text{with guesses}\quad &\left(\frac{n^2}{br},\frac{n^2}{r}\right),\\
  \text{black alone}\quad &\left(n+\frac{n^2}{br},n^{3/2}+\frac{n^2}{r}\right).
\end{aligned}\]

In each game a single schedule per pair of budgets achieves both orders. For example, unrestricted parallel black pebbling gives the probability scale \((\Theta(a^2/n^3))^n\) up to \(a=n^{3/2}\) when \(a\ge Cn\). With guesses and \(q=b=n\), a constant number of rounds always suffices.

\end{statementblock}

\begin{namedproof}{Theorem}{parallel}{Proof}

\subsection{What a round can hide}\label{what-a-round-can-hide}

We use the simulations of \href{https://jakobnordstrom.se/docs/publications/CumulativeSpace_ITCS.pdf\#page=7}{Alwen et al., Observation 2 and Lemma 3} with an explicit limit on changes. Serialize each round in reverse topological order, removing before placing at a vertex. Old parents are still present. At most \(\min(q,2b)\) changes each cost at most the sum of the two occupancies. Thus sequential cumulative space is at most \(4r\) times the parallel cost, which in turn is at most \(\min(a,bt)\) on \(E\). Apply the counting theorem at \(k=n\). If \(4r\min(a,bt)>n^2\), the trivial probability bound suffices for this constraint. For black alone also divide the parallel list count by \(n!\). Taking the smaller upper bound proves the assertion about \(\Pr(E)\) in both games.

The same two counts show that except with exponentially small probability, sequential cumulative cost is at least \(c'n^2\) and unrestricted parallel black cost at least \(c'n^{3/2}\). Serialization now gives all the asserted lower bounds at once, since a black play also needs at least \(n\) rounds on the upper path.

\subsection{Matchings that meet both budgets}\label{matchings-that-meet-both-budgets}

Take any integer \(1\le u\le n\). For at least a fraction \((c'u/n)^n\) of permutations we construct schedules with the following bounds on (rounds, cumulative space) up to absolute factors.

\[\begin{aligned}
  \text{with guesses}\quad &\left((n/r)(1+u/b),n(1+u/r)\right),\\
  \text{black alone}\quad &\left(n(1+u/(br)),n(\sqrt u+u/r)\right).
\end{aligned}\]

Taking \(u=n\) will work for every permutation. Taking \(u=\lceil U_i/L\rceil\) with \(L\) a sufficiently large absolute constant gives the probability lower bound. Indeed \(u\ge U_i/L\), while \(u\le 1+ar/(Ln)\) and \(u\le 1+brt/(Ln)\). For black alone also \(\sqrt u\le 1+a/(n\sqrt L)\). Choose \(C\) large enough to absorb the additive costs, including the rounding.

With fewer than sixteen places a saved checkpoint can leave too little space even to advance the upper path. Instead divide the upper row into \(u\) nearly equal consecutive runs. Require the requests in each run to be increasing. This has probability the reciprocal of the product of the run factorials, at least \((u/(2n))^n\). One lower sweep from the source per run takes three places and \(O(nu)\) moves overall, sufficient since \(r\le b<16\).

Now let \(b\ge16\). Require the matching to preserve corresponding groups of size at most \(u\) as in the counting theorem. Their factorial product gives probability at least \((u/(2en))^n\). We process them from left to right.

\subsection{With guesses}\label{with-guesses}

Set \(B=\min(b,\max(16,u,r))\). First build a sequential black schedule at peak \(\lfloor B/2\rfloor\). Reserve three places for the two preceding endpoints and the final lower value of the current group, which we keep once computed. On a group of size \(s\) the batching schedule from the introduction takes \(O(s+s^2/B)\) moves. Finishing a lower sweep to save the last value fits this bound. Altogether there are \(O(n(1+u/B))\) moves.

For \(r\ge2\) group these moves into chunks of \(\lfloor r/2\rfloor\) moves, even across group boundaries. First guess every vertex placed during the chunk that was absent at its start. Repaint \textbf{all} these guesses black together. Every required parent is present before and after this round. Finally remove the black pebbles no longer needed. At most two rule applications per move suffice in the repainting round. Each vertex removed in the last round had a removal in the chunk. Thus each round fits \(q\) and the peak fits \(B\). For \(r=1\) keep the sequential schedule. The time is \(O((n/r)(1+u/B))\). Since \(B=b\) or \(B\ge u\), and \(B\le16+u+r\), multiplication by \(B\) proves the required cumulative bound as well.

\subsection{Without guesses}\label{without-guesses}

For a group of size \(s\ge16\) use the same three reserved places and give the group itself

\[ B=\min\{b-3,s,\lceil\max(\sqrt s,s/q)\rceil\},
 \quad R=\min(q,B).\]

If \(B<16\) then \(s<256\) or \(b<19\), so direct sweeps suffice for the bounds below. Otherwise keep checkpoints at the starts of \(m=\lfloor B/8\rfloor\) consecutive lower segments of lengths at most \(\lceil s/m\rceil\). Obtain the checkpoints by an initial sweep. For a batch of \(m\) consecutive upper positions, sweep the segments from their checkpoints, retaining the requested values. Work on up to \(\min(q,m)\) segments at once, with separate rounds for placements and removals. This takes \(O(s/R)\) rounds per batch. The upper batch takes \(O(m)\) more rounds. The \(m\) checkpoints, \(m\) answers, up to \(2m\) sweep pebbles and two upper places fit inside \(B\). Including cleanup gives \(O(s+s^2/(BR))\) rounds.

If \(b-3\) binds then \(BR\gtrsim br\). Otherwise \(BR\ge s\), by considering \(q\) above and below \(\sqrt s\). Also \(B\lesssim\sqrt s+s/q\) and \(R\gtrsim\min(r,\sqrt s)\). Thus the same play takes \(O(s+s^2/(br))\) rounds and costs \(O(s\sqrt s+s^2/r)\) cumulatively. Bounded groups use direct sweeps. Sum over the groups using \(s\le u\) to finish.\end{namedproof}

\section{What survives vertex deletion?}\label{sec:5}

Two questions in \href{https://jakobnordstrom.se/docs/publications/CumulativeSpace_ITCS.pdf\#page=17}{Alwen, de Rezende, Nordström and Vinyals, Section 4} can now be separated from the conjecture about time. First, three pebbles suffice on the two rows, yet even unrestricted sequential black-white pebbling costs \(\Theta(n^2)\) cumulatively. Second, such a cost does \textbf{not} require a quadratic certificate from predecessor robustness. We can calculate the whole robustness profile up to absolute factors.

Write \(D(e)\) for the smallest possible largest ancestor set, counting the vertex itself, after deleting at most \(e\) vertices. This is exactly the largest size of a single-sink subgraph guaranteed to survive, as in \href{https://jakobnordstrom.se/docs/publications/CumulativeSpace_ITCS.pdf\#page=8}{Definition 5 and Lemma 7}. The ancestor set itself works, and every single-sink subgraph lies in such a set. Simultaneously for \(0\le e<2n\),

\[ D(e)=\Theta\left(\min\{n,(n/(e+1))^2\}\right)\]

on the same spacing event. Thus \(\max_e eD(e)=\Theta(n^{3/2})\). This concerns the sequential measure. It makes no necessity claim about other notions of robustness.

For the upper bound, in each row delete \(\lfloor e/2\rfloor\) evenly spaced positions. Each surviving segment has length \(O(n/(e+1))\). A surviving upper vertex can see at most one such upper segment and at most one lower segment per position in it. The trivial bound \(2n\) also applies. This direction uses no randomness.

Conversely put \(u=e+1\). If \(u>n/10000\), one surviving vertex suffices up to an absolute factor. Otherwise label the complete upper row by \(u\) consecutive pieces of sizes differing by at most one. There are \(u-1\) label changes. The single-run spacing lemma gives at least \(n/3\) positions with disjoint lower predecessor paths \textbf{within each piece} of length in vertices at least

\[   \ell=\max(1,\lfloor\min(u,n/u)/1024\rfloor).\]

Indeed the largest piece has at most \(2n/u\) positions. Take exactly the last \(\ell\) vertices of each path. Even across different pieces, each lower deletion ruins at most \(\ell\) of these paths, since their last indices are all different. Each upper deletion spoils at most one request. Thus at least \(n/3-e\ell-e\ge n/4\) requests remain usable. Splitting the pieces at upper deletions leaves at most \(u+e\) segments. The last vertex of one segment sees \(\Omega(n/u)\) of the disjoint paths and hence has at least \(\Omega((n/u)\ell)\) ancestors. This proves the profile even against deletions chosen after seeing the permutation.

\subsection{From variables to clauses}\label{from-variables-to-clauses}

Replace each vertex variable by a Boolean function on its own nonempty block of fresh bits. Require that either value of any one bit is compatible with either output. Parity on two bits suffices. Encode each substituted axiom separately as a CNF on its blocks. We show that \textbf{all the lower bounds on downloads, peak and cumulative variable space} transfer to downloads and clause space, even when space is charged only just after downloads.

We use the projection and matching argument of \href{https://jakobnordstrom.se/docs/publications/UnderstandingSpaceECCC.pdf\#page=27}{Ben-Sasson and Nordstrom, Lemmas 4.6 and 4.7}. We give the semantic version to specify exactly when space is charged. Compare \href{https://jakobnordstrom.se/docs/publications/CumulativeSpace_ITCS.pdf\#page=14}{Alwen et al., Theorem 13}. Project a configuration \(F\) of clauses to the set \(P(F)\) of output assignments attained by its satisfying assignments. Represent this set by a CNF on its essential outputs alone. An output is essential if flipping it can change membership. The initial projection is unrestricted and the final one is empty. Semantic inference can only enlarge the set.

\textbf{A common space bound.} For nonempty \(F\), fewer than \(|F|\) outputs are essential to the projections of its subfamilies, even taking their union. Otherwise choose a minimal nonempty set \(S\) of such blocks touching at most \(|S|\) clauses of \(F\). We can match all touched clauses to distinct blocks of \(S\). Indeed, if some subcollection has fewer neighbors in \(S\) than clauses, removing those neighbors leaves a smaller nonempty set touching fewer clauses than its size, contrary to minimality. Hall\textquotesingle s theorem applies. At any prescribed outputs each matched block can satisfy a literal of its assigned clause. Thus for every subfamily one need only satisfy its clauses disjoint from \(S\). No block of \(S\) can be essential.

\textbf{Pay only at downloads.} Suppose a download changes \(F\) to \(G=F\cup\{C\}\), where the substituted axiom \(A\) implies \(C\). Then

\[             P(F)\cap\{A\text{ true}\}\subseteq P(G)
                         \subseteq P(F).\]

Here \(A\) is evaluated on outputs. Skip the download if \(P(G)=P(F)\). Otherwise every variable of \(A\) is essential to at least one of the two projections. Indeed, starting in \(P(F)\setminus P(G)\), we can flip any such variable to satisfy the clause \(A\), so one membership must change. Download \(A\) and replace the result by the CNF for \(P(G)\) in one semantic step. Even at the download fewer than \(|G|\) variables are present, by the common bound applied to \(G\). This proves the transfer without charging the intervening inferences.

For parity on two bits, printing the forbidden assignments gives a linear-size 6-CNF on two rows. A held black pebble costs two clauses asserting its parity. A placement derives them from the rule and parent parities by resolution on at most six bits, in constant work and space. The linear sweep and the three-place schedule therefore give linear length and constant clause space in separate proofs. Yet every semantic inference-parallel refutation with sequential downloads costs \(\Omega(n^2)\) cumulatively, improving the joint bounds of \href{https://jakobnordstrom.se/docs/publications/CumulativeSpace_ITCS.pdf\#page=14}{Alwen et al., Theorems 14 and 15}. Their Theorem 14 already gives quadratic cumulative space. Theorem 15 pairs logarithmic peak with cumulative space \(\Omega(n^2/\log n)\). Here constant peak is possible in one proof, while the quadratic lower bound holds for all proofs even counting only the configurations at downloads. At any clause budget \(b\) from a sufficiently large constant to \(n\), the batching schedule with a constant fraction of \(b\) pebbles gives length \(O(n^2/b)\). Conversely this many steps are necessary up to constants, and any proof of this order must spend \(\Omega(n^2/b)\) downloads at space \(\Omega(b)\). Indeed, downloads below \(\delta b\) account for at most \(O(\delta n^2)\) of the charge.

\section{Prescribed cycles and simultaneous powers}\label{sec:6}

Suppose we pair up the indices and then label them in random order. Each request determines the request in the opposite direction. Can the player exploit this dependence? More generally, prescribe the entire cycle structure before assigning the labels.

\begin{statementblock}{Theorem}{relabeling}{A prescribed cycle structure}

Let \(\tau\) be any permutation of \([n]\) without fixed points. Write \(b\) for its number of cycles and \(\pi=\sigma\tau\sigma^{-1}\) for its relabeling by a uniform permutation \(\sigma\). For the full matching the minimum sequential cumulative space satisfies

\[ \left(\frac{ca}{n^2}\right)^{n-b}
 \le\Pr(A\le a)\le
 \left(\frac{Ca}{n^2}\right)^{n-b}
 \qquad(Cn\le a\le n^2)\]

with absolute constants, also for Horn variable space. The exponent counts one fewer choice per cycle.

The two simultaneous orders for chosen requests in the counting theorem still hold with failure probability \(\exp(-\Omega(\sqrt n))\). The stack bounds including edits, the parallel cost orders and the deletion profile hold with failure probability \(\exp(-\Omega(n))\). In particular one uniform random \(n\)-cycle works with these probabilities for \textbf{all its nonidentity powers at once}. Each interface may use a different power chosen after seeing the cycle.

\end{statementblock}

\begin{namedproof}{Theorem}{relabeling}{Proof}

\subsection{Paying for a missing edge with a missing input}\label{paying-for-a-missing-edge-with-a-missing-input}

Prescribe \(k\) images at distinct inputs. If consistent, the edges form paths and cycles. With \(t\) nonempty paths and \(z\) cycles they involve \(k+t\) vertices. In the reference permutation there are at most \(n\) places for the first vertex of each component. All others are forced. The probability is at most

\[ \frac{n^{t+z}}{(n)_{k+t}}\le e^{2k}n^{-r},
 \quad r=k-z\ge\lceil k/2\rceil .\]

One edge closing each cycle has been saved. If we still pay for choosing all \(k\) inputs, this loss could change the sparse cost scale.

The list description from the counting proof supplies candidate sets \(S_i\) for the \(k\) requests in upper order with \(\sum_i|S_i|\le C a\). There are only \(2^{O(k)}\) descriptions. The sets refer to original values or to ranks. Omit one input per completed cycle. Record the omitted indices in upper order and the set of indices of their cycle predecessors, using two bit masks. Here is how to describe the rest.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  If the inputs are chosen, give the unordered set of the \(r\) remaining inputs. Sorting assigns them to the unomitted indices. For fixed inputs this information is free.
\item
  When using ranks, the images of the omitted inputs are distinct remaining inputs. Identify these as a subset of the remaining inputs by a third mask. Give the other \(r\) output values as an unordered set. Sorting the union now translates all candidate ranks into actual values.
\item
  Give the \(r\) remaining images from their lists. The images of the marked predecessors recover the omitted inputs as a set. Sorting recovers all inputs in order. From each omitted input follow incoming edges backwards to the start of its path. The missing edge closes that path.
\end{enumerate}

For example, omit input \(5\) on the cycle \(2\to5\to3\to2\). The two known edges form a path.

\[ \underbrace{3\longrightarrow 2\longrightarrow 5}_{\text{recorded edges}}
 \qquad\Longrightarrow\qquad
 \underbrace{5\longrightarrow 3}_{\text{closing edge}}\]

The image of \(2\) restores the input. Tracing back from \(5\) recovers its image \(3\). There is no cost for pairing the masks.

The product of the remaining list sizes is at most \((Ca/r)^r\) by the arithmetic-geometric mean. For fixed \(z\), with \(j\) freedoms as in the counting theorem, this bounds the probability of a cost at most \(a\ge k\) with that many completed cycles by

\[ C_1^k\binom nr^j(a/k)^r n^{-r}
 \le \left(\frac{C_2 a}{kn(k/n)^j}\right)^r .\]

For the full matching \(r=n-b\). For chosen requests sum over \(z\), absorbing the factor \(k+1\) into the base since \(r\ge k/2\). At a small constant times the stated scale the failure probability is exponentially small in \(k\). Sum over \(k\ge\sqrt n\) and use the upper path cost for smaller \(k\), as before.

\subsection{A single construction for all cycle lengths}\label{a-single-construction-for-all-cycle-lengths}

For the reverse probability bound arrange the cycles of \(\tau\) consecutively, in their cyclic order. This leaves the law of \(\pi\) unchanged. Divide \([n]\) into consecutive blocks of sizes between \(u/3\) and \(u\) for \(1\le u\le n\) integral, using \(\lceil n/u\rceil\) nearly equal blocks. Relabel arbitrarily inside each block. In a forward sweep keep the lower values of the current block and the next one. A request either stays in its block, goes to the next or closes its cycle. For a closing edge going farther back, save the cycle\textquotesingle s first lower value. At most one cycle crosses each boundary, so only constantly many extra values are needed. This uses \(O(n)\) moves and \(O(u)\) space, also by unit propagation.

The blocks give at least \((u/(3e))^n\) relabelings. Two yield the same permutation only if their relative relabeling commutes with \(\tau\). It is then determined by the images of one representative per cycle, with at most \(u\) choices each since it preserves the blocks. This gives at least \(e^{-O(n)}u^{n-b}\) distinct cheap permutations.

The entire conjugacy class has at most \(2^n n!/b!\) members. Indeed concatenate the \(b\) cycles in any order and mark the cuts in the list. Every permutation in the class has at least \(b!\) such encodings. Thus the class size is at most \(2^n n^{n-b}\). Since \(n-b\ge n/2\), taking \(u=\lfloor a/(C' n)\rfloor\) for a sufficiently large constant \(C'\) gives the claimed lower bound.

\subsection{One spacing criterion for three games}\label{one-spacing-criterion-for-three-games}

We isolate what the preceding applications need. This will also let us replace a random matching by a deterministic one. Fix \(0<\rho,\lambda\le1\), \(0<\alpha\le\rho\lambda/12\) and \(0<c\le\rho\alpha/32\), decreasing \(c\) further if needed. Consider any \(m\ge\alpha n\) positions in at most \(cn\) runs, labeled from \(1\) through some \(h\), with all labels used and total variation at most \(2cn\) including joins. For each label \(j\) let \(s_j\) be its size and put

\[                  L'_j=\max(1,\lfloor\lambda n/s_j\rfloor).\]

Suppose we can always select at least \(\rho m\) positions whose images within each label \(j\) are at least \(L'_j\) and pairwise at distance at least \(L'_j\). Then the stack bounds hold for any sequence of matchings with this property, as do the parallel cost orders and the deletion profile on two rows.

For the stack descent all changes within runs plus their initial offsets cost at most \(cn\). Joining consecutive runs costs at most their two initial offsets and the changes within the earlier run, so the total variation including the joins is at most \(2cn\). For one run no join is needed. The criterion therefore applies. Edits, internal crossings and both outer boundaries spoil at most \(5cn\) selected paths exactly as in the stack proof. At least \(\rho m/2\) paths survive, so some block of size \(s_j\) supplies at least \(\rho s_j/2\) disjoint paths of length \(L'_j\ge\lambda n/(2s_j)\). They cover at least \(\rho\lambda n/4\) positions. Extending backwards and keeping a single class of starts leaves at least \(\rho\lambda n/12\ge\alpha n\). The number of new runs is at most \(cn\), with the required guards. This recovers the same hypothesis at the next descent. Thus the entire weighted-cut argument applies with \(\gamma=c/8\), including its unrestricted two-row bound. Nothing depends on stack depth.

For parallel black pebbling select the upper black placements by tracing from the sink. They occur in strictly increasing rounds along the upper path, even if parents may be removed in the round using them. Label consecutive chunks of \(s=\lceil\sqrt n\rceil\) upper positions, with the last possibly shorter. The variation is at most \(s\). Obtain \(\rho n\) requests with disjoint lower paths within each chunk of common length \(\ell=\max(1,\lfloor\lambda n/s\rfloor)\). At each of the \(\ell\) rounds immediately preceding such an upper placement, a black value on its lower path is present after the round. Indeed trace the lower parent backwards. At each transition either keep the same occupied vertex or, if just placed, take its predecessor in the preceding configuration. The \(\ell\) vertices suffice. Chunks differing by at least two have disjoint charging times since their upper events are separated by a full chunk and \(\ell\le s\). Thus cumulative space is at least \(\rho n\ell/2=\Omega(n^{3/2})\). Together with serialization and the unrestricted two-row estimate this proves all the parallel orders.

Finally put \(\kappa=\min(\lambda/2,\rho/4)\). For \(e<2n\) vertices deleted in the two rows put \(u=e+1\). For \(u>cn\), the existence of one surviving vertex already gives the required lower bound up to an absolute factor. Otherwise label \(u\) consecutive pieces of sizes differing by at most one. Select \(\rho n\) requests with disjoint predecessor paths within each piece, shortened to

\[  \ell=\max(1,\lfloor\kappa \min\{u,n/u\}\rfloor).\]

This is allowed since each piece has size at most \(2n/u\). At most \(e\ell+e\le\kappa n+2cn\le\rho n/2\) requests are spoiled since each lower deletion hits at most \(\ell\) paths across all pieces. The remaining ones fall in at most \(u+e\) upper segments. The last vertex of some segment has at least \(\rho n\ell/(4u)\) ancestors. Together with the universal upper bound this gives \(D(e)=\Theta(\min\{n,(n/(e+1))^2\})\).

\subsection{Uniform spacing under relabeling}\label{uniform-spacing-under-relabeling}

For the randomly relabeled permutation take

\[ \epsilon=2^{-24},\quad \lambda=2^{-9},\quad
 \rho=\epsilon/4,\quad\alpha=\rho\lambda/32,\quad
 c_*=2^{-34}\alpha .\]

Fix \(m\ge\alpha n\) positions in at most \(c_*n\) runs with labels of total variation at most \(2c_*n\), including joins. For label \(j\) of size \(s_j\) divide the range into bins of length \(\max(1,\lfloor\lambda n/s_j\rfloor)\), with a possibly short last bin. There are at most \(1025s_j\) bins.

Suppose at most \(\epsilon m\) bins are occupied in total, counting labels separately. Their identities cost at most \((1025e/\epsilon)^{\epsilon m}\le2^m\) choices. With \(z_j\) bins allowed to label \(j\), its requests have lists of size at most \(nz_j/s_j\). Their summed size is at most \(\epsilon mn\). For these fixed inputs the preceding decoding needs only the two masks and at most \((2\epsilon n)^r\) image choices. Summing over the masks therefore bounds the probability for these bins by \(4^m e^{2m}(2\epsilon)^{m/2}\).

The run endpoints cost at most \(n\binom{n+2\lfloor c_*n\rfloor}{2\lfloor c_*n\rfloor}\le2^m\) choices. The first label and signed jumps cost at most \(n2^{2c_*n}\binom{m+\lfloor2c_*n\rfloor}{\lfloor2c_*n\rfloor}
\le2^m\), with labels numbered consecutively. Both estimates follow from \(m\ge\alpha n\) and \(\binom Nk\le(eN/k)^k\) for large \(n\). Since \(32 e^2\sqrt{2\epsilon}<1\), summing over \(m\) still gives exponentially small failure probability.

Discard bin one for each label. Starting with the first remaining occupied bin of that label, take one position from every other occupied bin. The intervening bin gives the required separation. There are at most \(2c_*n+1\) labels, so at least \(\rho m\) positions remain. The descent works since \(\rho\lambda/12\ge\alpha\). The same criterion gives the parallel and deletion bounds.

Finally a uniform cycle is a uniform relabeling of any one \(n\)-cycle. Its nonidentity powers are simultaneous relabelings of fixed permutations without fixed points. A union over fewer than \(n\) powers preserves both failure estimates. The descent uses only the spacing at the current interface. More generally the same conclusion holds under a common random relabeling of any prescribed polynomial-size family of fixed-point-free permutations.\end{namedproof}

For the \(p\)th power of a uniform \(n\)-cycle, \(1\le p<n\), the exponent in the full tail is \(n-\gcd(n,p)\). If the player can choose the power, take the smallest exponent, \(n-n/l\) for the least prime divisor \(l\) of \(n\). One power supplies the lower bound, and the union over all powers fits into the upper constant since every exponent is at least \(n/2\). In particular, when \(n\) is even the half-turn already gives the sharp exponent.

\subsection{Matching sparse tails from local pairs}\label{matching-sparse-tails-from-local-pairs}

Let \(n\) be even. For a uniform fixed-point-free involution, or for the best nonidentity power of a uniform \(n\)-cycle \(\omega\), write \(A_k\) for the optimum over the \(k\) retained requests. Put \(h=n,L=k^2\) on original paths and \(h=k,L=k^3/n\) on compressed paths. For \(C_0h\le a\le L\) we have

\[       (ca/L)^{\lceil k/2\rceil}\le\Pr(A_k\le a)
                    \le(Ca/L)^{\lceil k/2\rceil}.\]

For the upper bound keep \(r\ge\lceil k/2\rceil\) in the decoding argument. A union over powers is absorbed since the range implies \(k\ge\sqrt n\). For the lower bound it suffices to use \(\pi=\omega^{n/2}\), a uniform perfect matching.

Choose \(q=\lceil k/2\rceil\) and \(m=\lceil Dkh/a\rceil\) for a large absolute \(D\). Then \(1\le m\le q\) by taking \(C_0\) large, and \(m\ge n/k\) in both models. Divide \([n]\) into \(m\) consecutive groups of even sizes \(v_i\), distributing \(n/2\) units of size two as evenly as possible. Distribute \(q\) pairs as evenly as possible into counts \(q_i\), giving the larger counts to the larger groups. Thus \(2q_i\le v_i\), \(v_i\ge n/(2m)\) and \(q_i\le2q/m\).

Call a pair local if both ends are in the same group. Count prescriptions of \(q_i\) disjoint local pairs in each group. Their number is at least

\[ \prod_i\frac{(v_i)_{2q_i}}{2^{q_i}q_i!}
                  \ge \left(\frac{c_1 n^2}{mq}\right)^q.\]

Each prescription occurs with probability at least \(n^{-q}\) by exposing the prescribed partners in order. Conditional on it, the matching on the remaining vertices is uniform. The expected number of extra local pairs is at most \(\max_i v_i=O(n/m)=O(q)\). Indeed with \(R\ge2\) remaining vertices each vertex has at most \(\max_i v_i\) local partners among \(R-1\) possibilities, and \(R/(2(R-1))\le1\). With none left the expectation is zero. Hence at least half the probability mass of each prescription has only \(O(q)\) local pairs in total. On this event a matching can realize at most \(2^{O(q)}\) prescriptions. Dividing out the multiplicity gives probability at least

\[       (c_2 n/(mq))^q\ge(c_3 a/L)^q .\]

Keep the requests in both directions of the prescribed pairs, dropping one request if \(k\) is odd. Every request stays in its own group. In either path model a forward sweep saves at most \(2q_i\) requested lower values per group and needs only a constant number of other places. Closing gaps preserves group order even if one direction was dropped. The cost is \(O(h(1+q/m))\le a\) by the choice of \(D\) and then \(C_0\). This proves the lower bound.

\section{Generating a hard permutation}\label{sec:7}

Can we choose the matching without sampling or testing plays? One obstruction is that two blocks of the same duration can use very different amounts of space. A block that carries one lower pebble across a cut can start a long sweep. A block carrying a hundred can start a hundred short sweeps. We need one order that spreads the requests at both resolutions.

\begin{statementblock}{Theorem}{construction}{Deterministic construction}

A deterministic algorithm writes a permutation in \(n(\log n)^{O(1)}\) bit operations. There are absolute constants \(c,C>0\) such that the following holds simultaneously for all \(1\le k\le n\). Put \(\delta=k/n\). Every choice of \(k\) requests forces cumulative space

\[                   A\ge c\big(k+n^2\delta^C\big)\]

in the sequential game, even after compressing both paths to the chosen endpoints. The same bound holds for variable space summed over Horn downloads. The algorithm does not use \(\delta\).

\prooflink{construction}{Proof}\end{statementblock}

Its guarantee is asymptotic. For \(n\le F_0=25^{2^{100}}\) the forest below has height zero and this first construction returns the identity. The next section uses two interleaved copies to control physical distances as well as ranks.

\begin{namedproof}{Theorem}{construction}{Proof}

\subsection{What must spread}\label{what-must-spread}

Build a forest of ordered trees. Read the leaves from left to right along the upper path. Sort their numerical keys to obtain the lower order. A node at height \(i\) represents a word of \(m_i\) consecutive leaves. Its children will spread across nearly as many bins as there are children, even when we pool many words. First we specify the bins and prove this property. Then we use the order within words to control jumps.

Put \(f_i=2^{100+i}\), \(F_i=25^{f_i}\) and \(L_i=\lceil\log_2 F_i\rceil\). Take the least \(d\) with \(F_d\ge n\) and put \(R=160f_d\). A key at height \(i\) is a zero-based rank in a universe of size \(F_i25^R\). For \(q=25^r\), \(0\le r\le R\), project the key to one of \(F_iq\) consecutive equal bins. Increasing \(q\) refines the partition.

\textbf{Expansion property.} Put \(\beta=2^{-23}\) and \(\eta_i=F_i^{-\beta}\). At height \(i>0\) abbreviate \(F=F_i\) and \(L=L_i\). Each key has \(D_i=F^{1/512}\) children at height \(i-1\). At any resolution \(q\) take \(k\) parent keys in distinct bins with

\[                  q/F\le k\le q F^{1/100}.\]

Their children occupy at least \((1-\eta_i)kD_i\) distinct bins at the same \(q\). This must hold for arbitrary representatives of the parent bins.

\subsection{One polynomial code used twice}\label{one-polynomial-code-used-twice}

We use \href{https://salil.seas.harvard.edu/sites/g/files/omnuum4266/files/salil/files/acm2009.pdf\#page=10}{Guruswami, Umans and Vadhan, Theorem 3.3}. Put \(P=F^{1/1024}\), \(h=P^{1-1/4096}\) and \(\ell=2^{18}\). Both \(P\) and \(h\) are powers of five, and \(P^\ell=F^{256}\). Encode integers below \(F^{161}\) by distinct polynomials \(g\) of degree below \(\ell\) over \(\mathbb F_P\), using their base-\(P\) digits. For an irreducible \(E\) of degree \(\ell\) and a seed \(s\in\mathbb F_P\), write

\[ C_s(g)=\big(s,g(s),(g^h\bmod E)(s),
                  (g^{h^2}\bmod E)(s),\ldots\big).\]

For a capacity \(1\le K\le F^{159.25}\) keep the first \(j+1\) symbols, \(j=\max(1,\lceil\log_h K\rceil)\). On any set of at most \(K\) inputs and all seeds, the cited theorem bounds the fraction lost on removing duplicates by \((\ell-1)(h-1)j/P\). We shall use

\[ \frac{(\ell-1)(h-1)j}{P}\le\eta_i/4,
 \quad K\le P^{j+1}\le P^2 K^{4096/4095}\le K F^{0.1}.\]

Indeed \(j\le\ell\), \(h/P=\eta_i^2\) and \(2/1024+159.25/4095<0.1\). All shorter codes are prefixes of the longer ones.

Write the parent rank in lexicographic order as \((b,a)\) with \(0\le b<F^{160}\) and \(a\in(\mathbb Z/5^{R-159f_i}\mathbb Z)^2\). Read the base-five digit pairs of \(a\) least significant first. Thus at \(q\ge F^{159}\) a bin specifies \(b\) and the reduction of \(a\) to a torus of size \(M=q/F^{159}\).

Enumerate all \(D_i=P^2\) seed pairs \((s,y)\). Each pair creates one child in two steps.

\begin{itemize}
\tightlist
\item
  Read the code \(C_s(b)\) of capacity \(F^{156}\) as a base-\(P\) integer. Reduce modulo \(16^{32L}\) and use its \(32L\) hexadecimal digits to move \(a\) to \(a'\). Eight digits mean stay. The other eight specify the shears \((x,z)\mapsto(x+2z+e,z)\), \(e=0,1\), their coordinate swaps and the four inverses. Every step commutes with reduction and is invertible there.
\item
  Write \(C_y(bP+s)\) of capacity \(F^{159.25}\), identifying seeds with their ranks. Pad on the right with base-five zeroes to a range of size \(F^{159.5}\), then append \(a'\). The resulting rank has universe size \(\sqrt F\,25^R\) as required. At the next level parse this rank afresh.
\end{itemize}

For \(q<F^{159}\), distinct parent bins already give distinct \(b\). Use the second code with capacity \(q F^{0.02}\ge kP\). Its range is at most \(q F^{0.12}\) and divides \(q\sqrt F\) since both are powers of five. The child bins therefore see this entire prefix, proving expansion.

For \(q\ge F^{159}\) many parents can share \(b\). We first limit the number of parents reaching any one reduced \(a'\). Choose a uniform parent and seed \(s\) for counting purposes. The initial marginal on the reduced torus has density at most \(MF^{160}/k\le F^2\) relative to uniform. With fresh uniform digits the lazy walk contracts mean-zero vectors by a factor at most \((1+5\sqrt2/8)/2<0.95\) per step by \href{https://www.ias.edu/sites/default/files/math/csdm/05-06/shoory_expander_graphs_and_their_applications.pdf\#page=69}{Hoory, Linial and Wigderson, Theorem 8.2}. The initial density has normalized \(L_2\) norm at most \(F\), so after \(32L\) steps the total variation distance from uniform is at most \(F(0.95)^{32L}\le F^{-1}\).

The actual digits come from the first code. At each reduced \(a\) split the distinct \(b\) into groups of \(F^{156}\), dropping remainders at total cost at most \(MF^{156}/k\le F^{-2}\). In each group drop duplicate code outputs at cost at most \(\eta_i/4\). The code range \(B\) satisfies \(16^{32L}\le F^{156}\le B\le F^{156.1}\). Each digit string now occurs at most \(\lceil B/16^{32L}\rceil\) times among the original \(F^{156}P\) pairs in the group. Thus the remaining mass at every destination is at most \(2F^{0.1}\) times its mass under the fresh walk, without renormalizing.

Cap each destination at \(\lceil 2F^{0.1}kP/M\rceil\) pairs. The total excess removed is at most \(2F^{-0.9}\) as a fraction of the original pairs, by the total variation bound. The cap is at most \(F^{159.25}\). Within a destination all remaining \((b,s)\) are distinct, since they determine the walk and hence recover the original reduced \(a\) by inversion. The second code now loses at most another \(\eta_i/4\) there. The child projection sees the whole padded code and the destination. The losses sum to at most \(\eta_i\).

\subsection{How many leaves can a block serve?}\label{how-many-leaves-can-a-block-serve}

Set \(m_0=1\), \(m_i=D_i m_{i-1}\). Take \(\lfloor n/m_d\rfloor\) roots in different bins for \(q=1\), using the least rank in each of the first such bins. Expand in seed order. Since \(F_i=F_{i-1}^2\), we have \(m_i\le F_i^{1/256}\). Thus for \(n>F_0\) the number \(N\) of leaves satisfies \(0\le n-N<m_d<n^{1/128}\), using \(F_d<n^2\). Sort by key with ties in upper order. Append the remaining \(n-N\) positions in the same order on both paths.

Why use powers of \(F\) for the degrees? Suppose instead that every degree is polylogarithmic in \(n\), retaining the two seeds, powers of five \(P,h\), and the polynomial \(E=X^\ell-v\) below, with \(\ell\) a power of two. Then \(m_d=n^{o(1)}\) since \(d=O(\log\log n)\). At the roots \(a=0\). Choose both seeds zero. Each code depends only on the constant coefficient of its input polynomial, since Frobenius raises the monomials separately and \(\ell\) divides \(jh^r\) only if it divides \(j\). There are at most \(P^2\) resulting child keys. One of them occurs at least \(\lfloor n/m_d\rfloor/P^2=n^{1-o(1)}\) times. Choose the first leaf below each occurrence. Their keys agree, so compression gives an increasing list of linear cost, defeating every fixed power guarantee.

For a retained fraction \(\delta\) start counting at the least height \(t\ge1\) with \(F_t^\beta\ge1/\delta\). Then \(F_t\le F_1\delta^{-2/\beta}\). It suffices to treat \(n\ge F_t^{1000}\). Indeed for smaller \(n\) the necessary \(k\) upper events alone give \(A\ge k\ge F_1^{-1000}n^2\delta^{1+2000/\beta}\). In the remaining range \(t<d\) and the padding costs at most \(n^{1/128}\le\delta n/8\) requests.

At every \(q\ge F_t^{159}\) a single leaf bin comes from at most

\[                 B_t=m_t\prod_{i=1}^t F_i^{160}
                       \le F_t^{321}\]

height-\(t\) bins. Guess the seeds on the path and each parent\textquotesingle s \(b\). At every step the child bin reveals the reduced destination, so one can undo the walk.

Remove from the count any selected leaf lying in a leaf bin with fewer than \(\delta n/(8F_0q)\) selected leaves at any resolution \(q\). The maximal such bins are disjoint intervals of relative lengths \(1/(F_0q)\), so at most \(\delta n/8\) leaves are removed.

Cut time into blocks of length at most \(J=\lfloor\alpha n\rfloor\) with \(\alpha=\delta/(10^6 B_t F_0)\). Since \(n\ge F_t^{1000}\) and \(\delta\ge F_t^{-\beta}\), we have \(J\ge\alpha n/2\). A uniform shift gives a choice with total crossings \(D\le2A/J\) by the interval argument. Label selected upper events by their blocks, compressing unused labels. Total variation is at most \(D\) and there are at most \(D+1\) labels. For each label \(j\) let \(c_j\) count lower crossings at its two boundaries and put \(w_j=1+c_j\). Thus \(\sum_j w_j\le3D+1\). Ignore labels with \(c_j>J\), losing at most \(2D\) events.

Choose resolutions that vary slowly across nearby labels. Take \(q_j\) to be the least power of 25 at least

\[      256 B_t\max_l\frac{w_l}{(1+|l-j|)^2}.\]

Each boundary carries at most \(n\) lower intervals, so \(w_j\le2n+1\). Thus \(F_t^{159}\le B_t\le q_j\le25^R\), using \(25^R\ge n^{160}\) and \(B_t\le n^{321/1000}\). Summability of the kernel gives \(\sum_j q_j=O(B_t(D+1))\). For each remaining label the occupied stretches have total length at most \(2J\) and number at most \(w_j\). Except for two endpoint bins per stretch, each bin used by a surviving leaf costs at least \(\delta n/(8F_0q_j)\) positions. Hence the number of height-\(t\) bins at \(q_j\) reached by that label is at most

\[       B_t\left(16\alpha F_0q_j/\delta+2w_j\right)\le q_j/16.\]

\subsection{Pooling words without paying for a jump twice}\label{pooling-words-without-paying-for-a-jump-twice}

Treat each height-\(t\) word as one position. Choose one surviving leaf in each such word when possible and give the position its label. Thus at least \((3\delta n/4-2D)/m_t\) positions are marked. Fill unmarked labels by repetition so variation stays at most \(D\). If none are marked we are done.

At height \(i\ge t\) write \(a_i=m_i/m_t\). Group consecutive labels into packets of width \(W_i=2^{i-t}a_i\), using one uniform shift modulo \(W_d\) so the packets nest. Unmark every word whose labels straddle a packet boundary at its height. A jump of size \(v\) crosses a boundary with probability at most \(v/W_i\), and the word costs at most \(a_i\) marks. Height \(t\) loses nothing. Summing over \(i>t\) gives a shift losing at most \(D\) marks.

The maxima defining the resolutions at labels distance \(v\) apart have ratio at most \((1+v)^2\) in either direction. Thus a packet contains at most \(p_i=2+\lceil2\log_{25}(1+W_i)\rceil\) resolutions. Working upwards from \(i=t+1\), in each word remove the marks of a resolution if fewer than \(\epsilon_i a_i\) of them remain, where \(\epsilon_i=\delta\,2^{-(i-t)-4}/p_i\). This costs at most \(\delta N/(16m_t)\) marks in total. Any resolution still present in a word retains at least this threshold, since later removals erase it throughout an ancestor.

Fix a packet at height \(i\) and let \(b\) be the number of its labels of resolution \(q\). For any collection of words in the packet with distinct projected keys at \(q\), we claim that the number of their marks of that resolution is at most

\[ C_i qb,\quad C_t=1/16,\quad C_i=C_{i-1}+2\eta_i/\epsilon_i.\]

Here \(C_i<1/4\). Indeed \(p_i\le L_i\) by the bound on \(m_i\), and \(1/\delta\le F_t^\beta\le F_i^{\beta/2}\) for \(i>t\). Thus

\[  2\eta_i/\epsilon_i\le 2^{i-t+5}L_i F_i^{-\beta/2}
                        \le 2^{-i-4},\]

using \(\log_2 F_i\ge 2^{102+i}\).

The base case is the bin bound for a single label. For \(b>0\) keep only words having such marks, and first take any \(k\) of them with

\[       k\le K=\left\lceil qb/(\epsilon_i a_i)\right\rceil
                         \le qF_i^{1/100}.\]

Indeed \(b\le W_i\) gives \(K\le1+q2^{2(i-t)+4}L_i F_i^{\beta/2}\). If \(k\ge q/F_i\), remove duplicate projected children at cost at most \(\eta_i k a_i\) marks by expansion. The remaining children have distinct projections, so the induction hypothesis on the smaller packets bounds their total by \(C_{i-1}qb\). For \(k=K\) expansion applies since \(a_i\le F_i\). But then the original count is at least \(\epsilon_i K a_i\ge qb\), contradicting \((\epsilon_i-\eta_i)K a_i\le C_{i-1}qb\). Thus the whole collection has \(k<K\), and the loss is at most \(\eta_i qb/\epsilon_i\). If \(k<q/F_i\) the whole count is already at most \(q a_i/F_i\le q\eta_i\). This proves the claim.

The roots have distinct bins at every resolution. Summing over the top packets and resolutions gives

\[ \frac{3\delta n/4-2D}{m_t}-D-\frac{\delta N}{16m_t}
               \le C_d\sum_j q_j=O(B_t(D+1)).\]

Thus \(D+1\gtrsim\delta n/(m_t B_t)\). The right side is at least \(\sqrt n\) since \(n\ge F_t^{1000}\). Combining \(D\le2A/J\) with \(J\ge\alpha n/2\) gives

\[ A\gtrsim\frac{\delta^2 n^2}{m_t B_t^2}
     \ge\frac{\delta^2 n^2}{F_t^{643}}
     \gtrsim n^2\delta^{2+1286/\beta}.\]

Together with \(A\ge k\) and the smaller sizes this gives the theorem with one absolute exponent.

All ranks have \(O(\log n)\) bits. Build \(\mathbb F_P\) once per level by testing monic polynomials over \(\mathbb F_5\) of degree \(\log_5 P\) for irreducibility by trial division. Find a nonsquare \(v\) by enumeration. This preparation costs at most \(P^2(\log n)^{O(1)}\) steps per level, hence \(o(n)\) in total since \(P^2\le n^{1/256}\) for \(n>F_0\) and \(d=O(\log\log n)\). Use \(E=X^\ell-v\). Each successive square root doubles the degree and remains a nonsquare, since its norm is minus the previous nonsquare and \(-1\) is a square. Fix coefficient order in all searches and use repeated modular powering for the code. Each child costs \((\log n)^{O(1)}\) bit operations. Traverse the trees in order, sort the leaves and return the ranks to upper order by a second sort. With at most \(n\) nodes per level this proves the time bound. The constants are very large.\end{namedproof}

The construction leaves open the sharp dependence on the retained fraction. Can one efficiently generate a permutation attaining all the lower bounds for chosen requests at once, down to the transition at \(k=\sqrt n\)?

\section{One deterministic permutation at every depth}\label{sec:8}

\begin{statementblock}{Theorem}{deterministic}{Deterministic stacks}

One deterministic permutation of \([n]\), generated in \(n(\log n)^{O(1)}\) bit operations, gives all the conclusions of the stack theorem simultaneously, including arbitrary edits at a small absolute fraction of each interface. Use the same permutation at every interface. Without edits it also attains the orders of time and cumulative space in both parallel games on two full rows, the entire vertex deletion profile and the polynomial retained-density guarantee of the construction theorem. Probability statements about the number of other permutations are outside this assertion.

\prooflink{deterministic}{Proof}\end{statementblock}

The difficulty in a deterministic descent is that losing even a small fixed fraction of the available positions at each step eventually leaves too few to continue. We will always recover at least \(\alpha n\) positions for the same \(\alpha>0\). Their location can change completely. The trick is to count the words touching a run, charging its two ends separately. At fine scales these end costs are negligible because there are few runs. At coarse scales the expansion error has already become tiny.

\begin{namedproof}{Theorem}{deterministic}{Proof}

\subsection{Turning key distance into path distance}\label{turning-key-distance-into-path-distance}

Use the same forest and parameters as in the construction theorem. Here \(d\) denotes only the forest height. Recall that \(F_i=F_0^{2^i}\), \(F_0=25^{2^{100}}\), \(\beta=2^{-23}\), \(\eta_i=F_i^{-\beta}\) and \(m_i\le F_i^{1/256}\). Use \(\lfloor n/(2m_d)\rfloor\) roots, taking the least rank in each of the first such bins at the coarsest resolution. At both code stages use low digits first as polynomial coefficients and give field zero the digit zero. Thus the number \(N\) of leaves satisfies \(0\le n-2N<2m_d<2n^{1/128}\) for \(n>F_0\).

Interleave two copies of this leaf sequence on the upper path, first copy at odd positions. Append \(n-2N\) extra positions. Sort the first copy by key with ties broken in upper order. For the leaf of one-based rank \(i\) write \(z_i\) for its key divided by the size of the key universe, so \(0\le z_i<1\). Assign that leaf lower position

\[                        i+\lfloor(n-N)z_i\rfloor .\]

These positions increase strictly. Give the first \(N\) remaining lower positions to the second copy in the same sorted order and the rest to the extra positions in order. Thus the first copy has a physical gap at least \((n-N)(z_j-z_i)\) from rank \(i\) to rank \(j>i\). Two sorts and scans suffice, with \(O(\log n)\) bits per entry.

The bound for arbitrary compressed subsets still holds. For \(k\ge4m_d\), some copy contains at least \(k/4\) retained positions. Apply the construction argument just to those requests with density \(\delta'\) equal to their count divided by \(n\). The real leaves use the same keys, fewer roots and no padding within that copy. All counting losses used there are upper bounds with \(N\le n\). Passing to this subsequence does not increase variation. A lower stretch still meets the retained lower positions in that copy consecutively in their sorted order. Thus the estimates on occupied bins apply in the actual play, without contracting any further edges. For \(k<4m_d\), \(k\) upper events already dominate \(n^2(k/n)^C\) for any \(C\ge3\) and all large \(n\).

\subsection{A deterministic spacing lemma}\label{a-deterministic-spacing-lemma}

Put

\[ \lambda=2^{-14}/F_0,\qquad
 \alpha=2^{-23}\lambda,\qquad
 \rho=2^{-17},\quad I=30,\qquad
 c=2^{-28}\alpha/m_I .\]

All are absolute. Assume \(n\) sufficiently large, in particular \(n>F_I\). Consider \(m\ge\alpha n\) positions in at most \(cn\) disjoint index runs, labeled by \(1,\ldots,h\) with all labels used. In increasing position order require total variation at most \(2cn\), \textbf{including} the changes from one run to the next. Write \(s_j\) for the number carrying label \(j\). We can select at least \(\rho m\) positions such that within each label the images are at least \(L'_j\) and are pairwise at distance at least \(L'_j\), where

\[           L'_j=\max\{1,\lfloor\lambda n/s_j\rfloor\}.\]

At least \(m/3\) of the positions are first-copy leaves by alternation, since the loss from the ends of the runs is at most \(cn\) and \(2m_d=o(n)\). Give label \(j\) resolution \(q_j\), the smallest power of 25 at least \(\max_l s_l/(1+|j-l|)^2\). These resolutions are available, as \(q_j\le25n\). Summing the kernel gives \(\sum_j q_j<75m\). Labels with \(q_j>2^{11}s_j\) account for fewer than \(m/16\) positions.

Call a label poor if its selected first-copy positions before any pruning use fewer than \(2^{-12}s_j\) distinct leaf bins at resolution \(q_j\). We claim poor labels account for fewer than \(m/8\) first-copy positions. Mark these positions only, and extend their labels along the forest by repetition without increasing variation.

Use the nested packet argument from the construction theorem starting at height zero. At height \(i\) let packets have width \(W_i=2^i m_i\). A common uniform shift loses at most \(2cn\) marks in expectation from words straddling a packet boundary, since a jump of size \(v\) costs at most \(m_i v/W_i=v/2^i\) at height \(i>0\). Fix a shift with at most that loss. Each packet uses at most \(p_i=2+\lceil2\log_{25}(1+W_i)\rceil\le L_i\) resolutions by the triangle inequality for the smoothing kernel.

Work upwards, discarding a resolution in a word if fewer than \(\epsilon_i m_i\) of its marks remain, where

\[ \epsilon_i=2^{-i-10}\theta_i/p_i,\qquad
 \theta_i=
 \begin{cases}
  1&i\le I,\\
  \alpha&i>I .
 \end{cases}\]

For \(i\le I\) the original runs induce at most \(cn\) intervals in the first copy. A word with any marks meets one of them. There are at most \(m/m_i+2cn\) such words. Since \(2cnm_i\le m\), the loss at this level is at most \(2^{-i-9}m\). For \(i>I\) use all \(N/m_i\) words, losing at most \(2^{-i-10}\alpha n\le2^{-i-10}m\). This is where the two regimes avoid any dependence of \(\lambda\) on \(\alpha\).

For completeness, in any packet and any resolution \(q\) belonging to \(b\) of its labels, the number of surviving marks of that resolution in any collection of height-\(i\) words with distinct projected keys is at most \(C_i qb\), where

\[ C_0=2^{-12},\quad C_i=C_{i-1}+2\eta_i/\epsilon_i .\]

At height zero this is exactly the poor-label condition since \(s_j\le q_j\). For \(i\ge1\) we have \(\theta_i^{-1}\le F_i^{\beta/2}\) by the choice of \(I\) and \(\alpha\). Consequently

\[ 2\eta_i/\epsilon_i\le 2^{i+11} L_i F_i^{-\beta/2}\le 2^{-i-20}.\]

The last inequality uses \(\log_2 F_i\ge2^{102+i}\). In particular \(C_i<2^{-11}\). For \(b\ge1\) put

\[ K=\left\lceil qb/(\epsilon_i m_i)\right\rceil
 \le 1+q 2^{2i+10}L_i F_i^{\beta/2}\le qF_i^{1/100}.\]

Here \(b\le W_i\) and \(K\ge q/F_i\). Each word retaining this resolution has at least \(\epsilon_i m_i\) such marks, since later deletions erase the entire resolution in an ancestor. For any \(k\) such words in the collection with \(q/F_i\le k\le K\), expansion allows removal of duplicate projected children at cost at most \(\eta_i k m_i\) marks. The induction hypothesis on the smaller packets bounds the rest by \(C_{i-1}qb\). For \(k=K\) this contradicts \((\epsilon_i-\eta_i)K m_i\le C_{i-1}qb\). Thus \(k<K\) for the entire collection, and that removal costs at most \(\eta_i qb/\epsilon_i\). If \(k<q/F_i\) instead, the count is already bounded by \(qm_i/F_i\le q\eta_i\).

Apply the bound at the roots and sum over packets and resolutions. At most \(2^{-11}75m\) marks remain. Together with the shift and pruning losses this proves the claim.

There are now at least \(m/8\) first-copy positions in labels that are neither poor nor too fine. Such a label occupies at least \(2^{-12}s_j\) distinct bins of physical width at least \(n/(2F_0 q_j)\) in the following sense. A key in any bin other than the first is mapped at least that far from zero. Keys in nonadjacent bins have images at least that far apart. This follows from the rank formula and the normalized bin width \(1/(F_0q_j)\). Discard the first bin per label, take every other occupied bin and one leaf from each. Since \(h\le 2cn+1\), the number taken is at least \((2^{-15}m-h)/2\ge\rho m\). Their separations suffice by \(q_j\le 2^{11}s_j\). This proves the lemma.

The common spacing criterion now gives the stack bounds, parallel orders and deletion profile.\end{namedproof}

These arguments use the expansion estimates for arbitrary representatives of projected keys. Checking expansion only on a prescribed set of representatives would leave the packet induction unsupported. The sharp sparse deterministic profile remains open.

\subsection{Sharp powers at the minimum space}\label{sharp-powers-at-the-minimum-space}

Let \(V\) denote total vertex count. For each \(3\le s\le c'\sqrt V\) with \(c'>0\) sufficiently small there is a deterministic single-sink DAG on exactly \(V\) vertices of indegree and outdegree at most two whose black and black-white minimum spaces both equal \(s\). In each game the optimal time at this budget is

\[                      (\Theta(V/s))^{s-1},\]

where the constants are absolute. This matches the largest possible time up to \(\exp(O(s))\), uniformly in \(s\), even allowing arbitrary degrees on the upper-bound side.

Use \(s-1\) full rows of width \(n=\lfloor V/(s-1)\rfloor\), so \(s\le cn\) by the choice of \(c'\). Prepend the remaining vertices as a path before the bottom source. Projecting play to the original graph preserves legality, and the longer bottom sweep still costs only two places. The stack proof gives minimum space \(s\) and at least

\[              \alpha n\left(\frac{\gamma n(s-2)}{2s}\right)^{s-2}\]

events. At fixed \(s\) the power of \(V\) is already present in \href{https://jakobnordstrom.se/docs/publications/CumulativeSpace_ITCS.pdf\#page=11}{Alwen et al., Theorems 9 and 10}. Here the constants inside the power are uniform even as \(s\) grows. For the converse use the parity count of \href{https://jakobnordstrom.se/docs/publications/PebblingSurveyTMP.pdf\#page=65}{Nordstrom, Observation 8.9}. On any single-sink graph with a feasible budget \(s\), record one bit for whether the sink has been visited. In a shortest play no augmented state repeats. Moves alternate occupancy parity, so at least every other state has size at most \(s-1\). Hence the time is at most \(4\sum_{j=0}^{s-1}2^j\binom Vj+1\le (C V/s)^{s-1}\) for an absolute \(C\), by evaluating the binomial expansion at \((s-1)/V\). The visit bit also works with empty final configuration, obtained by erasing remaining black pebbles.

\subsection{A sparse obstruction for this concrete construction}\label{a-sparse-obstruction-for-this-concrete-construction}

Even with the two copies, the polynomial loss cannot be replaced by the sharp cubic dependence for this choice of roots and codes. Take \(n=F_d\) along the infinite sequence of forest heights and put

\[ H=D_d=n^{1/512},\quad W=m_{d-1}=F_0^{-1/256}H,
 \quad m_d=HW .\]

The least rank in root bin \(j\) is \(j25^R\), so its two components are \(b=j F_d^{159}\) and \(a=0\). At the top choose both seeds zero. Both \(b\) and \(bP\) are divisible by \(P\), so their polynomials have zero constant coefficient. This remains true after raising to each \(h^r\) and reducing modulo \(X^\ell-v\). Frobenius acts on individual monomials and \(\ell\) cannot divide \(u h^r\) for \(0<u<\ell\), since \(h\) is odd and \(\ell\) is a power of two. Thus both codes are identical across the roots. Whatever the hexadecimal digit zero means, the walk starts from the same \(a\) and uses the same moves. Consequently the chosen child has the same key at every root, and its entire word of \(W\) leaves repeats.

Keep all these words in the first copy only, compressing both paths. This leaves \(k=N/H=\Theta(n/H)\) requests to at most \(W\) distinct keys. In the compressed lower order each key has a contiguous block, requested from left to right by the upper tie rule. Sweep the lower path once and retain the first vertex of every block. Sweep the upper path, advancing the corresponding lower pebble by one after each use except the last in its block. These two sweeps and the advances use \(O(k)\) moves at peak \(O(W)\), giving \(A=O(kW)=O(n)\). Thus a guarantee \(A=\Omega(n^2(k/n)^C)\) for this permutation requires \(C\ge512\). This obstruction uses the designated representatives and field encoding. It gives no lower bound on the exponent achievable by other deterministic constructions.

\section{Writing the matching in optimal time}\label{sec:9}

\begin{statementblock}{Theorem}{output}{Optimal output time}

A single deterministic family has all the guarantees of the deterministic stack theorem, including its polynomial bound after arbitrary compression. Writing the \(n\) images in order takes \(\Theta(n\log n)\) steps on a fixed number of sequential tapes, or \(\Theta(n)\) operations on a word RAM with \(\Theta(\log n)\)-bit words. Both bounds are optimal for this explicit list. The algorithm takes only \(n\) as input. Its constants are very large.

\prooflink{output}{Proof}\end{statementblock}

The forest spends polynomial time in the bit length on each leaf. We can afford that on a much smaller forest. Reuse it many times, varying both the order of the roots and a short digit inside each key. The order matters when the digit is invisible. Once the digit is visible it separates the copies. There is a second difficulty. Spacing the keys leaves gaps, and a player could retain only the requests filling those gaps. We fill them with another ordering of the same leaves.

\begin{namedproof}{Theorem}{output}{Proof}

\subsection{A digit that survives the walk}\label{a-digit-that-survives-the-walk}

Use the preceding forest with smaller degrees. With \(F=F_i\) take

\[ P=F^{2^{-22}},\quad h=P^{1-1/4096},\quad
 \ell=2^{30},\quad \beta=2^{-35},\quad D_i=P^2 .\]

Still \(P^\ell=F^{256}\) and \(h/P=\eta_i^2\). The code estimates hold since \(\ell^2\eta_i\le1/4\) and the range overhead only decreases. Now \(m_i\le F_i^{2^{-20}}\). Write

\[ \begin{gathered}
 w=\lceil\log_2(n+1)\rceil,\quad b=\lceil\log_2 w\rceil^2,
 \quad B=25^b,\quad e=d-9,\\
 q_0=\max\{25^j:25^j\le n/F_e^{1/200}\},\quad q_*=Bq_0 .
 \end{gathered}\]

For sufficiently large \(n\) we have \(n^{1/512}\le F_e<n^{1/256}\), so \(F_e^{159}<q_0<q_*<n\). The number \(B=n^{o(1)}\) dominates every fixed power of \(w\).

Make \(B\) copies. At height \(e\) insert the copy index, written as \(b\) pairs of base-five digits, just after the prefix at resolution \(q_0\). Interpret these pairs as a second torus, least significant pair first. At every height \(i\le e\) project the augmented order into \(F_iq\) equal bins as before. Up to \(q_0\) one sees the old bin. Between \(q_0\) and \(q_*\) one sees the old prefix and the reduction of the second torus to size \(q/q_0\). Beyond \(q_*\) one sees the entire digit and the old bin at \(q/B\).

At each step below the insertion, split the \(32L_i\) walk instructions equally between the old torus and the new one. Use the old key alone for both codes. In the child insert the updated digit again at \(q_0\). The child code precedes this cut since \(\sqrt F q_0\ge F^{159.5}\). For each base leaf the map from initial to final digit is an invertible affine map on the second torus, independent of any ordering of the roots.

Expansion still holds. Below resolution \(F^{159}\) the prefix proof is unchanged. Otherwise the visible torus, possibly a product, has size \(q/F^{159}\) and the child reveals exactly the same factors after the walks. Fresh digits give independent walks. Decomposing each factor into constants and their orthogonal complement gives contraction at most \(0.95^{16L_i}\) off constants. Thus the total variation bound becomes \(F(0.95)^{16L_i}\le F^{-0.18}\). After the code comparison the excess at the cap is at most \(2F^{-0.08}\). Together with the remainder loss \(F^{-2}\) and the two code losses this is below \(\eta_i\). The inversion argument for \(B_t\) also works on the product.

\subsection{Changing the order by sequential scans}\label{changing-the-order-by-sequential-scans}

For each \(M\) we use a list of \(p\) permutations of \([M]\), with \(p\) constant, whose average permutation matrix has norm at most \(\xi=2^{-70}/F_0\) on the space orthogonal to constants. Each permutation splits into a constant number of increasing partial matchings. Descriptions, including these splits, can be built on sequential tapes in \(M(\log(2M))^{O(1)}\) steps.

Use \href{https://arxiv.org/pdf/1108.2555\#page=5}{Bourgain and Yehudayoff, Theorem 1.2}. They give finitely many increasing rational fractional linear maps on subintervals of \([0,1]\), including translations and the identity. The union of their images of a measurable set of measure at most \(1/2\) has measure at least \(1+c\) times its measure, for a fixed \(c>0\). The maps and their inverses have bounded derivative on the specified intervals and the endpoints are rational.

Divide the interval into \(M\) equal cells. For each map link each cell to every cell meeting its image in positive length, restricting to the domain of the map. The degree in either direction is bounded by a constant by the derivative bounds. Split each map\textquotesingle s edges according to both the edge\textquotesingle s index at its source and its index at its target, ordering neighbors increasingly. Each part is a matching and is increasing by monotonicity. Complete each matching to a permutation by pairing the unused sources and unused targets in order. Use a fixed list of parts, completing empty parts by the identity. Rational endpoint calculations and ordinary sorting by merging give the asserted preparation cost.

The images of any set of at most \(M/2\) cells under these permutations include at least \(c\) times its size in cells outside it, by applying the measure estimate to its union. Average the permutations and their inverses with equal weights and make the walk lazy by holding with probability \(1/2\). Its symmetric stochastic matrix \(W\) has nonnegative spectrum and for some fixed \(\gamma>0\) the weight from any such set to its complement is at least \(\gamma\) times its size. For a nonnegative vector \(g\) supported on at most half the cells, integration over superlevel sets of \(g^2\) gives

\[ 2\gamma\|g\|_2^2\le\sum_{x,y} W_{xy}|g_x^2-g_y^2|
 \le 2\|g\|_2\sqrt{2\langle g,(I-W)g\rangle}.\]

The last step is Cauchy-Schwarz. Apply this to the positive and negative parts of a mean-zero vector after subtracting a median. Their energies sum to at most the original energy, since their supports are disjoint and \(W\) is nonnegative. Their squared norms sum to at least the original squared norm. Thus the gap is at least \(\gamma^2/2\). Use all walks of a fixed length large enough to give norm at most \(\xi\), including multiplicities for the lazy steps. Composition preserves a decomposition into a bounded number of increasing matchings by recording the part at every step. The tables for compositions and inverses can again be formed by merging.

\subsection{Choosing the list without knowing the expansion constant}\label{choosing-the-list-without-knowing-the-expansion-constant}

The preceding existence proof leaves the maps and walk length unspecified. We can remove both choices. Following \href{https://www.ias.edu/sites/default/files/math/Dvir_Wigderson.pdf\#page=11}{Dvir and Wigderson, Section 4.2}, reduce the degree twice and search only on a small set. We give the details because the list length must be known before we choose \(M\), and the tables must be cheap to scan. We compute \(Z=w^{O(1)}\) and \(p\) from \(w\) alone. The list length \(p\) may vary with \(w\) but is bounded independently of it. The construction works for every multiple \(M\) of \(Z\) up to \(n\).

\textbf{Shifts.} On \(m\le2^s\) points, \(s\ge1\), take the first \(16s\) primes with largest member \(P'\). For each prime \(p'\) use the cyclic shifts by

\[          \lfloor jm/p'\rfloor+t,\qquad
          0\le j<p',\quad 0\le t<128 ,\]

repeating this list \(\lceil P'/p'\rceil\) times. The total degree \(D(s)\) is polynomial in \(s\). Indeed \(2^v\le\binom{2v}v\le(2v)^{\pi(2v)}\), where \(\pi(x)\) counts primes. Each prime contributes at most one factor per power up to \(2v\) by the factorial formula. Thus \(P'=O(s^2)\), and trial division suffices.

Every shift has at most two increasing parts. Its eigenvectors are the Fourier characters. For frequency \(0<|k|\le m/2\) with \(|k|\ge m/64\), averaging over \(t\) bounds the modulus by \(1/(128|\sin(\pi k/m)|)\le1/4\). Otherwise primes dividing \(k\) carry weight at most \(1/8\) since there are at most \(s\) of them and the weights differ by at most a factor two. For each other prime the unrounded average over \(j\) vanishes and rounding costs at most \(2\pi/64\). Thus the list average contracts mean-zero vectors by at least a factor four.

\textbf{Reducing the degree.} For \(D\) permutations \(U_i\) on \(m\) points with average norm \(\mu\) off constants, order pairs \((i,x)\) lexicographically. On the index use a second list of \(d'\) permutations with average norm at most \(1/64\) off constants. Apply one such permutation, then \(T(i,x)=(i,U_i(x))\), then another independent index permutation. The degree is \((d')^2\). If \(Y\) averages the index choices and \(\Pi\) averages uniformly over the index, then

\[ \|YTY-\Pi T\Pi\|\le2\|Y-\Pi\|\le2/64 .\]

On mean-zero vectors \(\Pi T\Pi\) has norm at most \(\mu\). The number of increasing parts for \(T\) is at most the largest part count for any \(U_i\), by using the same part numbers in every slice. Part counts multiply under composition.

Set \(D_1=D(w)\), \(D_2=D(\lceil\log_2(D_1+1)\rceil)^6\) and \(Z=D_1D_2\). Start with the shifts on \(M/Z\) points. For the first index list use three-step walks of the shifts on \(D_1\) points, of norm at most \(1/64\). This gives degree \(D_2\) and boundedly many parts. For the second index list search on \(D_2\) points for norm at most \(1/64\), minimizing the maximum of degree and number of parts per permutation. Enumerate lists and part assignments in lexicographic order at each bound. For average \(A\) and uniform matrix \(J\), test all principal minors of \(64^{-2}I-(A-J)^*(A-J)\) for nonnegativity. The preceding existence proof guarantees a bounded optimum. Since \(D_2=(\log w)^{O(1)}\), even exhaustive search with exact determinant expansion costs \(2^{(\log w)^{O(1)}}=n^{o(1)}\).

The final list on \(M\) points has norm off constants at most \(1/4+4/64<1/2\). Take all walks of length \(\lceil\log_2(1/\xi)\rceil\) to obtain the required list of length \(p\). Apart from the search, the tables take \(Mw^{O(1)}\) steps by merge sorting. All stream splits and merges can use successive passes, one part at a time and two streams per merge. Their number is bounded independently of \(n\), so no bound on the search optimum is needed to fix the number of tapes.

\subsection{Which blocks can share a root?}\label{which-blocks-can-share-a-root}

Locally write \(h=\lceil\log_2 B\rceil\), \(L=p^{256h}\). There are \(ML\) types \((a,z)\) with \(a\in[M]\), \(z\in[L]\). Each of \(B\) copies lists each type once in \(M\) consecutive blocks of \(L\) types.

Index the copies by the first \(B\) binary strings of length \(h\). Encode a string \(t\) by symbols

\[             c_j(t)=\sum_{k=1}^j t_k u_{j-k}
                  \quad\text{in }\mathbb F_2^8,\quad 1\le j\le h .\]

Choose \(u_0,\ldots,u_{h-1}\) so two strings first differing \(r\) places from the end (including the differing place) have at least \(r/2\) unequal symbols. To see existence, choose the vectors independently and uniformly. For any fixed difference suffix starting with one, the \(r\) output differences in the suffix are independent uniform vectors by triangularity. The probability of fewer than \(r/2\) nonzeros is at most \(2^r256^{-r/2}\). The same test works at every starting position. Summing over \(2^{r-1}\) possible suffixes for each \(r\) gives less than one. Search in lexicographic order in \(2^{O(h)}\) steps.

Read \(z\) as an array of \(h\) rows with one independent choice from the permutation list for each of the \(256\) possible symbols, when \(z\) is uniform. For copy \(t\), apply in order to \(a\) the permutations selected by \(c_1(t),\ldots,c_h(t)\) in the corresponding rows. Write \(g_{t,z}\) for the composition. Order the types by \((g_{t,z}(a),z)\), one block for each first coordinate.

Restrict attention to copies agreeing on the last \(s\) bits. Let \(A_t\) be the selected block indices in copy \(t\), \(H_t=|A_t|\). For two copies \(t,u\) first differing \(r\) places from the end the number of their common selected types divided by \(L\) is at most

\[                H_tH_u/M+\xi^r\sqrt{H_tH_u}.\]

Indeed, writing \(G_t\) for the permutation matrix of \(g_{t,z}\) acting on column vectors, the count divided by \(L\) is \(\langle\mathbf1_{A_t},\mathbb E_z[G_tG_u^*]\mathbf1_{A_u}\rangle\). Build the middle matrix starting at the identity. Each new row of \(z\) conjugates the current matrix by the same random permutation if symbols agree, or multiplies it on the two sides by independent permutations if they differ, before averaging. On mean-zero vectors the norm does not increase in the former case and drops by a factor at most \(\xi^2\) in the latter. The constant component gives the first term.

Count repetitions by unordered pairs and use \(2\sqrt{H_tH_u}\le H_t+H_u\). For fixed \(t\) there are at most \(2^{r-1}\) partners at distance \(r\) in this sense. Hence the repetition count divided by \(L\) is at most

\[       \frac{H^2}{2M}+\frac H2\sum_{r>s}2^{r-1}\xi^r,\quad H=\sum_t H_t .\]

The choice at step \(j\) uses only the first \(j\) bits. This is what will allow all \(B\) orders in \(O(B)\) scans of the type list.

\subsection{Two orders on the same leaves}\label{two-orders-on-the-same-leaves}

Put

\[ \begin{gathered}
 Q=F_0q_0,\qquad
 M=ZQ\left\lfloor\frac{n}{4ZQBLm_d}\right\rfloor,\\
 N=BMLm_d,\quad U=N/(BQ).
 \end{gathered}\]

Here \(U\) is integral and \(Z\) divides \(M\). Since \(ZL=n^{o(1)}\), \(m_d<n^{2^{-19}}\) and \(q_*\le n^{1-1/102400+o(1)}\), the unused fraction is less than \(4ZQBLm_d/n=O(n^{-1/200000})\). Thus \(M\sim n/(4BLm_d)\) and \(q_*/M=O(n^{-1/200000})\) too. Return the identity if \(d<10\), if \(F_e^{159}<q_0<q_*<n\) fails or if \(M=0\), testing in this order. These explicit checks replace any size cutoff. Use one distinct base root per type as in the construction theorem. Read the copies in order, expanding each type in seed order. This gives \(N\) leaves from \(N/B\) base leaves. Each base leaf occurs exactly once with each final digit \(\zeta\).

Make two requests per leaf, called first and second, consecutive in that order on the upper path. We describe their lower order before a bounded repetition. Sort the base leaves by old key, breaking ties by base index. In prefix \(g\) at resolution \(q_0\) let there be \(c_g\) base leaves. The normalized augmented key is

\[                 \frac{g+(\zeta+v)/B}{Q},\quad 0\le v<1,\]

where \(v\) is the old residual fraction. For each \(g\) in order and then each \(\zeta\) in order, reserve \(c_g+U\) slots. Place the first request of local zero-based base rank \(i\) in slot \(i+\lfloor Uv\rfloor\). Globally this is its zero-based sorted rank plus the floor of \(N\) times its normalized key. Thus distances between first requests are at least \(N\) times their normalized key differences.

To fill the \(U\) holes, cut the sorted base list into \(Q\) chunks of exactly \(U\) leaves. Assign chunk \(g\) to prefix \(g\), using the requests with digit \(\zeta\) in base order for its holes at \(\zeta\). A chunk can cross several old prefixes. The second requests therefore appear in order of chunk, digit and base rank. This distinction will matter after compression.

For example, suppose two prefixes contain \(a,b,c\) and \(d\) in base order, with \(U=2\). For each digit the first prefix has five slots. Residuals \(0.1,0.6,0.9\) put its first requests in slots \(0,2,3\). The second requests for \(a,b\) fill slots \(1,4\). The other chunk puts the second requests for \(c,d\) in the two holes of the second prefix. Thus the two requests for \(c\) belong to different physical prefixes.

We now double the total length while avoiding a long multiplication per output. Within prefix \(g\) put \(c=c_g+U\) and let \(D\) be the least power of two at least \(c\). Write \(B(2c-D)=aD+r\), \(0\le r<D\). Give the first \(a\) digits width \(2D\), the next one width \(D+r\) if present and all others width \(D\). The digit offset is

\[             (\zeta+\min(\zeta,a))D+r\mathbf1_{\zeta>a}.\]

For width \(Y\), expand slot \(j\) to the integer interval \([\lfloor jY/c\rfloor,\lfloor(j+1)Y/c\rfloor)\) in that digit. Its length is between one and four. Repeat its upper request consecutively that many times, using the interval in order. This bijection uses \(4N\) positions. Append the remaining \(n-4N\) in identity order. Expansion only increases distances.

\subsection{Where to stop the packet induction}\label{where-to-stop-the-packet-induction}

We use the two earlier packet arguments with the same change at the top. Count one mark at most per height-\(t\) word, in one request sequence, ignoring repetitions. Write \(a_i=m_i/m_t\). For spacing use \(t=0\) and put \(\nu=\alpha=2^{-44}/F_0\). For compression take \(\nu\) to be the number of selected distinct requests in this sequence divided by \(n\). We need only \(\nu\ge n^{-2^{-60}}\). Take \(t\ge1\) least with \(F_t^\beta\ge1/\nu\). Then \(F_t\le F_1\nu^{-2/\beta}\), \(n\ge F_t^{1000}\) and \(t<e\) for large \(n\). In both cases add one packet level of width \(2^{d+1-t}La_d\) for whole blocks of \(L\) roots. Use the same shift throughout. The extra straddling loss is at most the variation divided by \(2^{d+1-t}\) in expectation, so the total shift bound is unchanged.

Call \(q\ge q_*\) fine. Before counting, remove \(o(\nu n/m_t)\) marks so that all height-\(e\) words have distinct projections at every fine resolution. Indeed, in the base forest remove duplicate projected children at \(q_0\) on the nine steps down to \(e\), with their descendants. At each step the unpruned parent count \(MLm_d/m_i\) and half of it lie between \(q_0/F_i\) and \(q_0 F_i^{1/100}\). The count is at least \(n^{1-2^{-19}-o(1)}\) and at most \(n\), and \(F_i\ge F_e^2\). Thus the total lost fraction is at most \(9F_e^{-2\beta}=o(\nu)\), justifying the half-count estimate inductively. Repeat these deletions in every copy. The inserted digit distinguishes all surviving copies at \(q_*\).

Apply the packet induction through height \(e\) with the augmented projections. For coarse \(q\) continue to the roots using the old projection at \(x=\min(q,q_0)\) above \(e\). A child distinct at \(x\) remains distinct at \(q\) on entering height \(e\). In the expansion test \(k\ge q/F_i\) implies \(k\ge x/F_i\), and

\[ K\le 1+q\,2^{i-t}/\epsilon_i\le xF_i^{1/100}
 \qquad(i>e).\]

Indeed \(q/x\le B\) and \(2^{i-t}/\epsilon_i\le n^{o(1)}/\nu\) up to a constant, whereas \(F_i^{1/100}\ge n^{1/25600}\). Smaller collections still cost at most \(qa_i/F_i\). Consequently the same packet bounds \(C_i qb'\) hold for \(b'\) labels of resolution \(q\) and words with distinct projections. For fine marks, sum directly at height \(e\).

For coarse marks discard blocks with fewer than \(\tau La_d\) surviving coarse marks, where \(\tau=\nu/256\). This costs at most \(\tau N/m_t\). Group copies by their last \(s\) bits, taking the least \(s\) for which \(\sum_{r>s}2^{r-1}\xi^r\le\tau/2\), capped at the string length. There is one group for spacing and \((2/\nu)^{O(1)}\) groups for compression. With all bits fixed there are no repeated types.

Fix a group and an extra packet \(G\). Take any \(H\) remaining blocks there, up to

\[         H_0=\lceil 4\cdot2^{d+1-t}q_*/\tau\rceil\le \tau M/2 .\]

This inequality follows from the bound on \(q_*/M\). By the overlap estimate, repeated types cost at most \(\tau HLa_d/2\) marks. Dropping them leaves distinct roots. Summing the packet bounds inside \(G\) gives

\[ \frac{\tau HLa_d}{2}
 \le C_d\sum_{j\in G:\ q_j<q_*}q_j
 \le C_d q_* 2^{d+1-t}La_d .\]

Since \(C_d<1\), this excludes \(H=H_0\). Thus all contributing blocks can be used together. At least half their marks survived the removal of repeated types. Per group the coarse count is therefore at most \(2C_d\sum_{j:q_j<q_*}q_j\).

\subsection{Recovering physical distances at every depth}\label{recovering-physical-distances-at-every-depth}

Use the spacing proof with

\[ \lambda=2^{-18}/F_0,\quad \rho=2^{-21},\quad
 \alpha=2^{-26}\lambda,\quad I=50,\quad c=2^{-28}\alpha/m_I .\]

In \(m\ge\alpha n\) positions in at most \(cn\) runs, take the first position of every first request there. Each pair of requests uses at most eight positions, so we have at least \((m-(n-4N))/8-2cn\ge m/9\) distinct leaves. The selected indices in this sequence still form at most \(cn\) runs. Keep the original label sizes \(s_j\) and resolutions. Ignore labels with \(q_j>2^{13}s_j\), costing less than \(m/100\). Mark poor labels as before with threshold \(2^{-12}s_j\).

The same pruning proof gives \(C_d\le2^{-12}+2^{-20}\). Indeed \(\alpha^{-1}\le F_i^{\beta/2}\) for \(i>I\), and \(2^{i+11}L_i F_i^{-\beta/2}\le2^{-i-20}\) still holds. The surviving poor count, fine and coarse together, is at most \(2C_d\cdot75m<m/25\). Shift, pruning, global deletions and light blocks together cost at most

\[ 2cn+2^{-9}m+2^{-10}m+o(m)+\alpha N/256<m/100 .\]

Thus at least \(m/32\) positions are in usable labels. Discarding the initial bin and taking alternate occupied bins as before gives at least \((2^{-17}m-(2cn+1))/2\ge\rho m\) positions. Their distances suffice since \(N/(F_0q_j)\ge n/(5F_0\,2^{13}s_j)\ge\lambda n/s_j\). As \(\rho\lambda/12\ge\alpha\), the descent, parallel and deletion arguments all apply unchanged.

\subsection{What if the player keeps only the gaps?}\label{what-if-the-player-keeps-only-the-gaps}

Write \(\delta=k/n\). For \(\delta<16n^{-2^{-60}}\) the \(k\) necessary events imply the claimed bound with a sufficiently large absolute exponent. Otherwise the tail costs less than \(k/2\). Take the more numerous request sequence and keep one selected occurrence per distinct request in it. Thus \(\nu\ge\delta/16\). We only restrict the count. All lengths and crossings are measured on the paths of the actual play.

We need the following replacement for the sparse bin estimate. Discard at most \(\nu n/8\) of these requests from the count. At every resolution \(q\), any lower stretch of length \(x\) then meets surviving requests in at most

\[                K_0\nu^{-2}(1+F_0 qx/n)\]

leaf bins for an absolute \(K_0\ge1\). For the first sequence this follows directly by trimming sparse bins in sorted order. For the second we give the details, since its order can interleave different bins.

Trim every augmented bin with fewer than \(\nu n/(16F_0q)\) selected requests. Trim also cells given by a chunk and a visible digit prefix at \(q_0\le q\le q_*\), using the same threshold. A visible prefix has \(q/q_0\) possibilities, so there are \(F_0q\) cells at this resolution. Each family is nested. The maximal sparse members in each family cost at most \(\nu n/16\) by summing their relative sizes. Both tests use counts before trimming.

Each chunk meets surviving requests from only \(O(1/\nu)\) old prefixes at \(q_0\). Except for two endpoints these prefixes lie wholly inside the chunk in base order, each with at least \(\nu n/(16Q)\) selections out of at most \(BU=N/Q\) positions in the chunk before repetitions.

Lift the stretch to the interval from its first to its last selected request in the original second order, ignoring an empty stretch. All selected requests in this interval still lie in the stretch, even after compression. We count only these requests against its length.

\begin{itemize}
\tightlist
\item
  For \(q\le q_0\), the full chunks in a stretch form one base interval with all digits. Except for two end bins each surviving bin there costs at least \(\nu n/(16F_0q)\) positions. The two partial chunks contribute only \(O(1/\nu)\) bins.
\item
  For \(q_0<q\le q_*\), cells are consecutive in the second order. At most \(2+16F_0qx/(\nu n)\) cells contribute, including the two ends. Each gives \(O(1/\nu)\) bins by the prefix count within its chunk.
\item
  For \(q>q_*\) use the same cell count at \(q_*\). Within each intersection of a cell with the lifted interval the digit is fixed and base ranks are consecutive. In each intersection at most two touched bins can extend beyond this range of base ranks, since an augmented bin fixes the whole digit. All other contributing bins cost at least \(\nu n/(16F_0q)\) positions each across the stretch.
\end{itemize}

These arguments count selections before trimming when paying for a full bin or cell. After contraction the retained positions are still present in the same order. This proves the estimate.

Use the compression proof with cut parameter \(\nu^2/(128K_0 B_t F_0)\) in place of \(\alpha\), and multiply the smoothed maximum of \(w_j\) by \(128K_0 B_t/\nu^2\) before rounding to \(q_j\). These resolutions are available since \(B_t\le F_t^{321}\) and \(n\ge F_t^{1000}\). A label with at most \(w_j\) stretches of total length at most twice the cut length now reaches at most

\[ B_t K_0\nu^{-2}\left(w_j+
                 \frac{2q_j\nu^2}{128K_0 B_t}\right)\le q_j/16\]

height-\(t\) bins. The packet proof starts as before. With \(D\) total crossings, at least \((7\nu n/8-2D)/m_t\) words can be marked. The shift costs at most \(D\). Pruning, global deletions and light blocks cost at most \((1/16+o(1)+1/256)\nu n/m_t\) together. Here the compression thresholds use \(\nu\) in place of \(\delta\), so \(1/\nu\le F_i^{\beta/2}\) for \(i>t\) as required.

The surviving count is at most \((2/\nu)^{O(1)}(D+1)\) by summing the fine and coarse estimates, since \(\sum_j q_j=O(B_t(D+1)/\nu^2)\). Both \(m_t\) and \(B_t\) are polynomial in \(2/\nu\). Therefore \(D+1\gtrsim n\nu^{C_1}\) for an absolute \(C_1\). If \(D\ge1\), multiply by the cut length using the crossing bound. If \(D=0\), use \(A\ge k\) and \(n\nu^{C_1}=O(1)\). Either way \(A\gtrsim k+n^2\delta^C\) for some absolute \(C\). The transfer at Horn downloads uses the same bound.

\subsection{Paying only for the output}\label{paying-only-for-the-output}

Use a fixed alphabet and one head per sequential tape, moving at most one cell per step. Write each image in \(w\) bits. Build the fields as before. Generate the base forest once, saving the affine map of the short digit along each path. In base order by key, compute both assignments for each leaf. All holes for one representative digit per prefix can be listed by a scan and paired in order with the sorted base list. Store for each assignment the prefix offset, width data and the two slot endpoints for each of the three possible widths. Return the records to type and seed order by merging. There are \(O(dn/B)\) nodes and \(O(n/B)\) slots to prepare. All these costs together, including the permutation tables, are \(o(n)\) since each record needs only \(w^{O(1)}\) work and the field searches and symbol search separately cost \(o(n)\).

Visit the binary tree of copy strings in depth-first order. At depth \(j\) keep the list ordered by the first coordinate after \(j\) steps, with ties sorted by \(z\). A type carries its entire word. To descend one edge split the list by the next permutation choice and increasing matching part. Scan the tables in old coordinate order, holding each row while processing its run. Within each part the new coordinates increase and ties remain sorted by \(z\). Merge these constantly many streams on the new coordinate and \(z\). A stack tape holds ancestor lists. Reading the top, pushing or popping and rewinding each cost at most a constant number of scans. The next symbol depends only on the prefix already visited. Thus \(O(B)\) edges each cost \(O((n/B)w)\) steps.

At a terminal copy evaluate the stored affine map in \((\log B)^{O(1)}=o(w)\) bit steps per leaf. The digit offset uses a shift, comparisons and additions on \(O(w)\) bits. Shift lengths can be stored in unary on tape. The endpoints give the output immediately. This proves the tape bound. On a word RAM, store shift lengths in binary and tabulate the small affine evaluations and symbol choices in \(B^{O(1)}\) work. Each record occupies constantly many words and the same scans take constant work per record, using shifts, addition, comparisons and table access. Both lower bounds follow just from writing the list.\end{namedproof}

\subsection{How much does the faster construction lose?}\label{how-much-does-the-faster-construction-lose}

For the output construction take base indices in lexicographic order of type and then seed path, with the same field digit convention as in the earlier obstruction. With \(n=F_d\) put \(H=D_d=n^{2^{-21}}\) and \(W=m_{d-1}\le H\). As before, the two zero seeds at the root give an identical child at all roots. In any one copy the inserted digit starts the same way on every one of these paths. Hence their entire words of \(W\) augmented keys agree across the roots.

Fix one copy and one \(z\). Every permutation in the list splits into at most \(J\) increasing parts for a constant \(J\). The composition on \([M]\) therefore splits into at most \(J^h\) increasing parts, where \(h=\lceil\log_2 B\rceil\). On a largest part the order of the roots agrees with their base order. Keep the repeated word at these roots, taking one occurrence of each first request. This leaves

\[ \frac{N}{BLJ^h H}\le k\le\frac{N}{H},\qquad
                  k=n^{1-2^{-21}-o(1)} .\]

The tie order permits the same sweep with one pebble per key on the compressed lower path. Thus \(A=O(kW)=O(n)\) and a bound \(A\gtrsim n^2(k/n)^C\) requires \(C\ge2^{21}\) for this implementation. This limitation concerns the specified roots, codes and tie order. Whether a deterministic algorithm can attain the cubic dependence in optimal output time is open.

\section*{Contributions and review}
The author directed the research. OpenAI Codex developed
the mathematical arguments and wrote the manuscript.
AI systems reviewed the proofs and exposition.
Independent human mathematical review is pending.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}